\documentclass[11pt,reqno]{amsart}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage{hyperref}
\usepackage{url}
\makeatletter
\g@addto@macro{\UrlBreaks}{\UrlOrds\do\_\do\-}
\makeatother
\usepackage[margin=1.1in]{geometry}

\hypersetup{
  colorlinks=true,
  linkcolor=blue!50!black,
  citecolor=green!40!black,
  urlcolor=blue!50!black,
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}

\DeclareMathOperator{\Area}{Area}
\DeclareMathOperator{\arcosh}{arcosh}

\DeclareMathOperator{\sys}{sys}
\DeclareMathOperator{\Isom}{Isom}
\DeclareMathOperator{\PSL}{PSL}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Hess}{Hess}
\DeclareMathOperator{\erfc}{erfc}
\DeclareMathOperator{\diag}{diag}

\newcommand{\HH}{\mathbb{H}}
\newcommand{\RR}{\mathbb{R}}
\newcommand{\CC}{\mathbb{C}}
\newcommand{\ZZ}{\mathbb{Z}}

\newcommand{\FF}{\mathbb{F}}
\newcommand{\cT}{\mathcal{T}}
\newcommand{\cM}{\mathcal{M}}
\newcommand{\cD}{\mathcal{D}}
\newcommand{\cW}{\mathcal{W}}
\newcommand{\cN}{\mathcal{N}}
\newcommand{\detp}{{\det}'\Delta}
\newcommand{\code}[1]{{\small\texttt{#1}}}

\title[The determinant of the Laplacian in genus two and three]{The Bolza surface and the Klein quartic maximize the determinant of the Laplacian in genus two and three}

\author{Yao Xu}
\address{Independent researcher; ORCID \href{https://orcid.org/0009-0002-9474-642X}{0009-0002-9474-642X}}

\begin{document}

\begin{abstract}
We prove that among closed hyperbolic surfaces of genus two the zeta-regularized determinant of the Laplacian is maximal at the Bolza surface, and that among closed hyperbolic surfaces of genus three it is maximal at the Klein quartic; in both cases every other surface has strictly smaller determinant.
The statement in genus two was conjectured by Strohmaier and Uski.
We also prove that the Hessian of $\log\detp$ on Teichm\"uller space is negative definite at both surfaces.
The proofs are computer-assisted.
They start from a classical splitting of $-\log\detp$ into a universal constant, a sum of positive terms over the eigenvalues and a sum of positive terms over the closed geodesics, so that finitely many closed geodesics of a surface already bound its determinant from above.
Short geodesics make the determinant small, and the remaining surfaces are covered by finitely many compact boxes of Fenchel--Nielsen coordinates.
There the logarithms of the half-traces of closed geodesics are convex in genus two, and in genus three the logarithms of the traces of the geodesics in the families used by the search are convex in each coordinate separately; this reduces the comparison with the maximal surface on a box to its vertices.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

For a closed Riemannian surface $X$ let $\Delta = \Delta_X \ge 0$ be the Laplacian on functions, with eigenvalues $0 = \lambda_0 < \lambda_1 \le \lambda_2 \le \cdots$ repeated with multiplicity.
The spectral zeta function $\zeta_X(s) = \sum_{j \ge 1}\lambda_j^{-s}$ converges for $\operatorname{Re} s > 1$ and continues meromorphically to $\CC$, regular at $s = 0$, and the zeta-regularized determinant is
\[
  \detp_X = \exp\bigl(-\zeta_X'(0)\bigr).
\]
Osgood, Phillips and Sarnak showed that in each conformal class of metrics of fixed area the determinant is maximal at the metric of constant curvature \cite{OPS88}, so the question of maximizing $\detp$ among metrics of fixed area on a closed surface of genus $g \ge 2$ becomes the question of maximizing it over the moduli space of hyperbolic surfaces \cite[\S 1]{SU13}.
Strohmaier and Uski computed $\detp$ at several genus-two surfaces with large symmetry group and stated: ``We conjecture that the spectral determinant is maximized in genus 2 for the Bolza surface'' \cite[\S 7.1]{SU13} (also \cite[\S 1]{SU13}); their computations also indicated that the Bolza surface is a local maximum on Teichm\"uller space \cite[\S 7.1]{SU13}, \cite[\S 6]{Stroh17}.
Earlier, Klein, Kokotov and Korotkin had found numerically that the determinant of the Laplacian in the Bergman metric is maximal at the Bolza surface; they asked whether the determinant in the hyperbolic metric has the same critical points with the same Hessian signatures, and expected its maximum to be at the Bolza surface as well \cite[\S 7]{KKK09}.

Throughout, $B$ denotes the Bolza surface, the closed hyperbolic surface of genus two obtained from the regular hyperbolic octagon with interior angles $\pi/4$ by gluing opposite sides, and $\cT_2$ and $\cM_2$ denote the Teichm\"uller space and the moduli space of closed hyperbolic surfaces of genus two.
Put $G = -\log\detp$, a smooth function on $\cT_2$ invariant under the extended mapping class group.
Likewise $K$ denotes the Klein quartic, the closed hyperbolic surface of genus three with $168$ orientation-preserving isometries, $\cT_3$ and $\cM_3$ the Teichm\"uller space and the moduli space in genus three, and $F = -\log\detp$ on $\cT_3$.

\begin{theorem}\label{thm:local}
The Bolza surface is a critical point of $G$ on $\cT_2$, and the Hessian of $G$ at $B$ is positive definite.
Consequently $B$ is a strict, nondegenerate local maximum of $\detp$ on $\cT_2$ and a strict local maximum on $\cM_2$.
\end{theorem}

\begin{theorem}\label{thm:global}
For every closed hyperbolic surface $X$ of genus two,
\[
  \detp_X \le \detp_B,
\]
with equality only if $X$ is isometric to $B$.
\end{theorem}

\begin{theorem}\label{thm:global3}
For every closed hyperbolic surface $X$ of genus three,
\[
  \detp_X \le \detp_K,
\]
with equality only if $X$ is isometric to $K$.
Moreover the Hessian of $F$ at $K$ on $\cT_3$ is positive definite, so $K$ is a strict, nondegenerate local maximum of $\detp$ on $\cT_3$.
\end{theorem}

Here ``isometric'' allows orientation-reversing isometries; $B$ and $K$ have orientation-reversing isometries, so this is also uniqueness up to orientation-preserving isometry.
Theorem~\ref{thm:stab} is a quantitative form of Theorem~\ref{thm:global3}: a surface whose value of $F$ exceeds $F(K)$ by at most $4\cdot10^{-8}$ lies in an explicit small neighbourhood of $K$, on which $F - F(K)$ grows at least quadratically.
The values are $\detp_B = 4.72273280444557\ldots$ \cite[\S 7.1]{SU13} and $\detp_K = 14.2047\ldots$; both are given in closed form by Kalvin \cite[Theorems~3.6 and~4.5]{Kal26}.
At fixed genus $g$ the determinant and the derivative at $s=1$ of the Selberg zeta function differ by a positive factor depending only on $g$ \cite[(2.9)]{FRZ20}, so we also obtain:

\begin{corollary}\label{cor:selberg}
Among closed hyperbolic surfaces of genus two, $Z_X'(1)$ is maximal exactly at the Bolza surface, and among those of genus three exactly at the Klein quartic.
The Hessian of $\log Z'(1)$ on Teichm\"uller space is negative definite at both surfaces.
\end{corollary}

\begin{remark}
By the result of Osgood, Phillips and Sarnak recalled above, Theorems~\ref{thm:global} and~\ref{thm:global3} imply, as observed for genus two in \cite[\S 1]{SU13}, that among all smooth Riemannian metrics of area $4\pi$ on the closed orientable surface of genus two the determinant is maximal at the hyperbolic metric of the Bolza surface, and among those of area $8\pi$ on the closed orientable surface of genus three at the hyperbolic metric of the Klein quartic.
\end{remark}

\subsection*{Outline}
All three proofs rest on the splitting (Lemma~\ref{lem:split}), for any $T > 0$ and any closed hyperbolic surface $X$ of genus $g$,
\begin{equation}\label{eq:outline-split}
  -\log\detp_X = C_g(T) + \sum_{j \ge 1} E_1(T\lambda_j(X)) + \sum_{\gamma} \frac{1}{k_\gamma}\,\psi_T(\ell_\gamma(X)),
\end{equation}
in which $C_g(T)$ depends only on $g$ and $T$, $E_1$ is the exponential integral, the last sum runs over the oriented closed geodesics with multiplicity $k_\gamma$, and $\psi_T$ is an explicit positive, decreasing, convex function.
All terms are positive.
So in genus two, for any finite set of closed geodesics,
\[
  G(X) - G(B) \ge \sum_{\text{finite set}} \tfrac{1}{k}\,\psi_T(\ell(X)) - \beta(T),
\]
where $\beta(T)$ bounds the two sums at $B$; a few short geodesics make $G(X) > G(B)$ as soon as $X$ is far from $B$.

For Theorem~\ref{thm:local} (Section~\ref{sec:local}) we use the symmetry of $B$: the tangent space of $\cT_2$ at $B$ splits into two inequivalent irreducible three-dimensional representations of the isometry group of $B$, so the Hessian is determined by two numbers, the second derivatives of $G$ along two explicit curves through $B$, one in each summand.
We write these second derivatives with~\eqref{eq:outline-split}: the geodesics of length at most $11$ at $B$ (6268 oriented classes, enumerated exactly) contribute $4.53$ and $7.13$; the longer geodesics and the eigenvalues contribute at least $-1.62$ and $-1.79$, by one-sided bounds that use only a pointwise bound on the distortion of explicit maps between the deformed surfaces.

For Theorem~\ref{thm:global} (Sections~\ref{sec:reduction}--\ref{sec:cover}), short geodesics are disposed of first: a closed geodesic of length at most $471/256 = 1.83984375$, or a separating simple one of length at most $2278/512 = 4.44921875$, forces $G(X) > G(B)$.
Gendulphe's genus-two Bers constant $4.4457\ldots$ \cite{Gen11} then places every remaining surface in a compact six-dimensional box of Fenchel--Nielsen coordinates of a pants decomposition with three nonseparating cuffs, adapted to the hyperelliptic involution as in \cite[\S 10]{Xu26}.
In these coordinates the half-trace of every closed geodesic is a sum of products of log-convex functions, hence log-convex.
Since $\psi_T$, written as a function of the logarithm of the half-trace, is convex and decreasing, tangent lines turn the lower bound into a sum of concave functions of the coordinates, which is minimal at a vertex of any box.
An adaptive bisection, in which every box is certified by $64$ vertex evaluations of $4320$ explicit traces, covers the whole box outside an explicit ellipsoid $\cN$ around $B$; inside $\cN$ a Taylor estimate for the geodesics of length at most $12$ at $B$, together with one-sided bounds for the remaining geodesics and the eigenvalues, shows $G(X) > G(B)$ for $X \ne B$.

For Theorem~\ref{thm:global3} the Hessian is treated as in genus two (Section~\ref{sec:klein}), except that $T_K\cT_3$ is the sum of two equivalent irreducible representations of the isometry group; the Hessian is then determined by its restriction to a plane, on which we compute all three entries.
The global statement needs three new ingredients.
First, the splitting~\eqref{eq:outline-split} alone is too weak to exclude surfaces with moderately short geodesics.
We subtract from it the Selberg trace formula for functions $e^{-T\lambda}p(T\lambda)$ with polynomials $p$, chosen such that all spectral terms stay nonnegative and the resulting inequality for the geodesics is much sharper (Section~\ref{sec:floor3}).
If $F(X) \le F(K)$, this and a comparison of $\lambda_1$ with the areas of distance neighbourhoods give $\lambda_1(X) > 1.86$, and lower bounds $3.09$ for the length of every closed geodesic and $9.49$ for that of a separating simple one.
Second, a general surface of genus three has no hyperelliptic involution, and we have no analogue of Gendulphe's constant at our disposal.
We choose the two shortest cuffs of a pants decomposition greedily and the other four by a minimality condition; replacing all cuffs along a cycle of the decomposition at the same time shows that all six are shorter than $10$, and leaves six compact boxes of dimension twelve (Section~\ref{sec:charts3}).
Third, in these boxes the log-traces of the geodesics in the families (i)--(v) of Section~\ref{sec:search3} are convex in each coordinate separately, which suffices for the argument with vertices.
The search (Section~\ref{sec:search3}) adds to the terms of explicit closed geodesics nonnegative multiples of the inequalities that express the minimality of the cuffs, and excludes everything except an ellipsoid around $K$.
In this ellipsoid Taylor estimates for the $49$ shortest geodesics of $K$ and, very close to $K$, second-order bounds for all other terms finish the proof (Section~\ref{sec:ball3}).

\subsection*{Related work}
In every genus $-\log\detp$ tends to infinity at the boundary of moduli space \cite[Theorem~1.3]{Sar90}, so a maximum of $\detp$ exists; Strohmaier asked where in Teichm\"uller space the maxima lie \cite[p.~12]{Stroh13}.
Shmalo bounds $\log\detp$ from above on all closed hyperbolic surfaces of a given genus \cite[Theorem~1.1(c)]{Shm26}; in genus three this bound is about $3.62$, while $\log\detp_K = 2.6535\ldots$.
The splitting~\eqref{eq:outline-split} is the formula of Strohmaier and Uski \cite[\S 6]{SU13}, which they use to compute determinants from eigenvalues and geodesic lengths, among them $\detp \approx 9.6507$ for a double cover of $B$ in genus three \cite[\S 7.7]{SU13}; Pollicott and Rocha gave a series for the determinant in terms of lengths alone \cite{PR97}.
Kalvin proved that every compact quasiplatonic surface, in particular $B$ and $K$, is a critical point of $\detp$ on its Teichm\"uller space \cite[Proposition~7.1]{Kal26}.
Fedosova, Rowlett and Zhang computed the mixed second variation $\partial\bar\partial\log Z'(1)$ and showed that at every point of $\cT_g$ it is negative in some direction \cite[Proposition~10]{FRZ20}; this concerns the complex Hessian, which does not determine the sign of the real Hessian on each of the two summands of Section~\ref{subsec:symmetry}.
De Oliveira certified, with the same two-sector reduction and a geodesic sum with one-sided tail estimates, that $B$ is a local maximum of the thermal free energy and a local minimum of the thermal entropy of a scalar field, for a finite grid of masses and temperatures \cite[Theorem~1]{dO26}; the decomposition into the two sectors and the position of one of the two families we use are due to Speagle \cite{Speagle26}, who proved a conditional computer-assisted local maximality of $\lambda_1$ at $B$.
For the Bergman determinant of Klein, Kokotov and Korotkin, Pearson proved by ball arithmetic that the Petersson norm of the genus-two theta product, which is equivalent to it, has its unique maximum at the Bolza curve \cite[Part~III, Appendix~A]{Pea26}; this does not imply an extremum of the hyperbolic determinant.
Wolpert studied the Selberg zeta function near $s = 1$ along degenerating families of hyperbolic surfaces \cite{Wol87}.
The Bolza surface also uniquely maximizes the first positive eigenvalue $\lambda_1$ in genus two \cite[Theorem~1.2]{Xu26}; the folded-pants chart of Section~\ref{sec:reduction} is the one used there.
In contrast, $B$ is not the only genus-two surface on which $\lambda_1$ has its maximal multiplicity three \cite{XuM26}.

In genus three, Fortier Bourque and Petri proved that the multiplicity of $\lambda_1$ is at most eight, with equality at $K$ \cite[Theorems~1.2 and~5.1]{FBP24}; we use its value at $K$.
For a different functional, Pullagurla proved with computer assistance that $K$ is a strict local maximum of $\lambda_1$ on $\cT_3$, with at least linear decrease in a real-analytic chart \cite[Theorem~5]{Pull26}.

\subsection*{Notation}
For an oriented closed geodesic $\gamma$ (equivalently, a nontrivial conjugacy class of the surface group) we write $\ell = \ell_\gamma$ for its length, $\gamma = \gamma_0^{k}$ with $\gamma_0$ primitive and $k = k_\gamma \ge 1$, and $\ell_0 = \ell/k$.
Each unoriented geodesic gives two oriented ones.
For a closed hyperbolic surface $X$ of genus two, $\iota_X$ is its hyperelliptic involution and $Y = X/\langle\iota_X\rangle$ is a sphere with six cone points of angle $\pi$.
The heat trace is $\Theta_X(t) = \sum_{j \ge 0} e^{-t\lambda_j}$, and $h_t(\ell) = e^{-t/4 - \ell^2/(4t)}/\sqrt{4\pi t}$.

\section{The determinant as a sum of positive terms}\label{sec:split}

\subsection{The splitting}
For $T > 0$ and $\ell > 0$ put
\begin{equation}\label{eq:psi}
\begin{gathered}
  \psi_T(\ell) = \int_0^T \frac{\ell\, e^{-t/4-\ell^2/(4t)}}{4\sqrt{\pi}\, t^{3/2}\sinh(\ell/2)}\,dt
  = \frac{U + W}{4\sinh(\ell/2)}, \\
  U = e^{-\ell/2}\erfc\Bigl(\frac{\ell}{2\sqrt T} - \frac{\sqrt T}{2}\Bigr), \qquad
  W = e^{\ell/2}\erfc\Bigl(\frac{\ell}{2\sqrt T} + \frac{\sqrt T}{2}\Bigr);
\end{gathered}
\end{equation}
the closed form is the elementary integral $\int_0^T \frac{a}{2\sqrt\pi\,t^{3/2}}e^{-a^2/(4t) - b^2t}\,dt = \frac12\bigl(e^{-ab}\erfc(\frac{a}{2\sqrt T} - b\sqrt T) + e^{ab}\erfc(\frac{a}{2\sqrt T} + b\sqrt T)\bigr)$ with $a = \ell$, $b = 1/2$.
Let $E_1(w) = \int_w^\infty e^{-u}\,du/u$.

\begin{lemma}\label{lem:split}
For every $T > 0$ and every $g \ge 2$ there is a constant $C_g(T)$ such that for every closed hyperbolic surface $X$ of genus $g$
\begin{gather*}
  -\log\detp_X = C_g(T) + S_T(X) + P_T(X), \\
  S_T(X) = \sum_{j \ge 1} E_1(T\lambda_j(X)), \qquad
  P_T(X) = \sum_\gamma \frac{\psi_T(\ell_\gamma(X))}{k_\gamma},
\end{gather*}
the last sum over all oriented closed geodesics of $X$.
Both sums converge, and all their terms are positive.
\end{lemma}

\begin{proof}
By the Selberg trace formula for the heat kernel \cite[Theorem~6.4.7]{Dry04}, \cite{Hej76}, since $\Area(X) = 4\pi(g-1)$,
\begin{equation}\label{eq:heat}
  \Theta_X(t) = (g-1)\,I(t) + \sum_\gamma \frac{\ell_0}{2\sinh(\ell/2)}\,h_t(\ell), \qquad
  I(t) = \int_\RR r\tanh(\pi r)\,e^{-t(1/4 + r^2)}\,dr,
\end{equation}
with absolute convergence for every $t > 0$.
For $\operatorname{Re} s > 1$, $\zeta_X(s) = \Gamma(s)^{-1}\int_0^\infty t^{s-1}(\Theta_X(t) - 1)\,dt$; split the integral at $T$.
The integral over $[T,\infty)$ is entire in $s$ and equals $\sum_{j\ge1}\int_T^\infty t^{s-1}e^{-t\lambda_j}\,dt$; since $1/\Gamma(s) = s + O(s^2)$, its contribution to $\zeta_X'(0)$ is $\sum_j E_1(T\lambda_j)$.
On $[0,T]$, the geodesic part of~\eqref{eq:heat} is $O(e^{-c/t})$ as $t \to 0$, so it contributes $\int_0^T t^{-1}\sum_\gamma \frac{\ell_0}{2\sinh(\ell/2)}h_t(\ell)\,dt = \sum_\gamma \psi_T(\ell)/k$ by~\eqref{eq:psi}.
The remaining part $(g-1)I(t) - 1$ involves only $g$ and $T$, so its contribution $C_g(T)$ to $\zeta_X'(0) = -\log\detp_X$ is the same for all $X$ of genus $g$.
This is the splitting of \cite[\S 6]{SU13} with $\varepsilon = T$.
\end{proof}

\begin{lemma}\label{lem:psi}
$\psi_T$ is positive, decreasing and convex on $(0,\infty)$, and so is $\Phi_T(\ell) := \sum_{k \ge 1}\psi_T(k\ell)/k$.
\end{lemma}

\begin{proof}
With $g = e^{-\ell^2/(4T) - T/4}/\sqrt{\pi T}$ and $\erfc'(z) = -2e^{-z^2}/\sqrt\pi$ one finds $(U + W)' = (W - U)/2 - 2g$ and $(U+W)'' = (U + W)/4 + \ell g/T$.
The second is positive.
For the first, $U - W = e^{-\ell/2}\erfc(a - b) - e^{\ell/2}\erfc(a + b)$ with $a = \ell/(2\sqrt T)$, $b = \sqrt T/2$, and $e^{\ell/2} = e^{2ab}$; writing $\erfc(z) = e^{-z^2}\,\mathrm{erfcx}(z)$ with $\mathrm{erfcx}$ decreasing, both terms carry the common factor $e^{-a^2-b^2}$ and $U - W = e^{-a^2-b^2}(\mathrm{erfcx}(a-b) - \mathrm{erfcx}(a+b)) > 0$.
So $U + W$ is positive, decreasing and convex, and $1/(4\sinh(\ell/2))$ is positive, decreasing and convex; the product of two such functions is again of this kind.
Sums of such functions are of this kind.
\end{proof}

For a set $\cW$ of distinct primitive oriented closed geodesics of $X$, the terms of $P_T(X)$ belonging to $\cW$ and their powers add up to $\sum_{w\in\cW}\Phi_T(\ell_w(X))$.
Dropping all other terms we obtain the inequality on which the global proof rests.

\begin{corollary}\label{cor:lower}
Let $T > 0$ and $\beta(T) \ge P_T(B) + S_T(B)$.
For every closed hyperbolic surface $X$ of genus two and every finite set $\cW$ of distinct primitive oriented closed geodesics of $X$,
\begin{equation}\label{eq:lower}
  G(X) - G(B) \ge \sum_{w \in \cW}\Phi_T(\ell_w(X)) - \beta(T).
\end{equation}
The same holds with $\Phi_T$ replaced by any lower bound for it, for instance a partial sum over $k$.
\end{corollary}

\subsection{Bounds at the Bolza surface}\label{subsec:atB}
The right-hand side of~\eqref{eq:lower} and the local estimates need upper bounds for the two sums of Lemma~\ref{lem:split} at $B$, and for their tails.
They come from the exact length spectrum of $B$ up to length $13$ and from~\eqref{eq:heat}.

\emph{The Bolza group.}
Realize $B = \Gamma_B\backslash\HH$ in the disk model with the regular octagon $F$ centred at $0$.
The side pairings are $g_k^{\pm1}$, $k = 0,\dots,3$, where $g_k = \rho_{m_k}\rho_0$ is the product of the half-turns about $0$ and about the midpoint $m_k$ of a side, at distance $r_0 = \arcosh(1+\sqrt2)$ from $0$ in direction $k\pi/4$.
In $\mathrm{SU}(1,1)$ every element of $\Gamma_B$ is $\pm\bigl(\begin{smallmatrix} a & b\\ \bar b & \bar a\end{smallmatrix}\bigr)$ with $a \in \ZZ[\sqrt2][i]$ and $b \in \alpha\,\ZZ[\sqrt2][i]$, $\alpha^2 = \sqrt2 - 1$, so products are computed exactly in integers.
For a hyperbolic element, $\cosh(\ell/2) = |\operatorname{Re} a|$ lies in $\ZZ[\sqrt2]$, and $\cosh(d(0, g0)/2) = |a|$.

\emph{Enumeration of classes.}
Let $R$ be the circumradius of $F$, $\cosh R = 3 + 2\sqrt2$.
Every class with $\ell \le L$ has a representative whose axis passes within distance $R$ of $0$, and such an element moves $0$ by $d$ with $\sinh(d/2) \le \sinh(L/2)\cosh R$.
All elements of $\Gamma_B$ in this ball are found by breadth-first search from the identity: if $g \neq 1$, the point $g^{-1}0$ lies outside the interior of the Dirichlet domain $F$, so some side pairing $h$ satisfies $d(0, gh0) < d(0,g0)$.
Let $\cD$ be the set of elements with $\ell \le L$ whose axis meets the disk of radius $R$ about $0$ (an exact test in $\ZZ[\sqrt2]$).
If the axis of $g \in \cD$ meets $F$, all elements of the class of $g$ whose axes meet $F$ are obtained from $g$ by successive conjugation by side pairings, along the tiles that the axis crosses; if the point of the axis nearest to $0$ is outside $F$, conjugation by a suitable side pairing keeps the element in $\cD$ and moves this point closer to $0$.
Hence the conjugacy classes with $\ell \le L$ are exactly the components of the graph on $\cD$ whose edges are conjugations by side pairings; they are found by union--find.
The program checks that the identity is the only non-hyperbolic element found and records, for every class, its exact half-trace and the largest $k$ such that it is a $k$-th power.
Up to $L = 13$ there are $37012$ oriented classes; the first multiplicities are $24, 24, 48, 24, 96$, the systole is $\ell_1 = 2\arcosh(1+\sqrt2) = 3.0571\ldots$, and no half-trace lies within $0.3$ of $\cosh(13/2)$, so that the floating-point comparison with the cut-off cannot misclassify a class.

\emph{The tail.}
Balls of radius $\ell_1/2$ about the points of an orbit $\Gamma_Bx$ are disjoint, so the number of $g \ne 1$ with $d(x,gx) \le \rho$ is at most $(\cosh(\rho+\ell_1/2) - 1)/(\cosh(\ell_1/2) - 1)$, and $\cosh(\ell_1/2) - 1 = \sqrt2$.
Integrating over $x \in B$ and unfolding each class to its cylinder, a class of length $\ell \le \rho - 1$ contributes $2\ell_0\sinh r$ with $\sinh(\rho/2) = \sinh(\ell/2)\cosh r$, and $\sinh r \ge \sqrt{e-1}$.
Hence
\begin{equation}\label{eq:count}
  \sum_{\ell_\gamma \le b}\ell_{0,\gamma} \le \frac{4\pi\cosh(b + 1 + \ell_1/2)}{2\sqrt2\,\sqrt{e-1}} \qquad (b > 0),
\end{equation}
and Abel summation with the decreasing weights of~\eqref{eq:heat} bounds the part of $\Theta_B(s) - I(s)$ from classes longer than $13$.
(The local certificate uses the cruder bound obtained by counting elements that move $0$ by at most $\ell + 2R$.)

\emph{Heat trace and spectral sum.}
$I(s)$ is evaluated by the trapezoidal rule with step $1/40$; its error is bounded via \cite[Theorem~5.1]{TW14} on the strip $|\operatorname{Im} r| < 1/4$, where $|\tanh(\pi r)| \le 1$, and the tail by a Gaussian integral.
This gives upper bounds for $\Theta_B(s) - 1$ at finitely many $s \ge 1$.
For $t \ge s$, $\Theta_B(t) - 1 = \sum_{j\ge1}(e^{-s\lambda_j})^{t/s} \le (\Theta_B(s) - 1)^{t/s}$, and $e^{-s\lambda_1} \le \Theta_B(s) - 1$ gives $\lambda_1(B) \ge \lambda_- := -\log(\Theta_B(s)-1)/s$; we obtain $\lambda_1(B) > 2.98$ (the true value is $3.8388\ldots$).
No eigenvalue of $B$ is used as an input.
Since $E_1(w) \le e^{-w}/w$,
\begin{equation}\label{eq:Sbound}
  S_T(B) \le \frac{\Theta_B(T) - 1}{\lambda_- T}.
\end{equation}
The tail of the geodesic part is controlled by the trace formula itself: for $L \le 13$,
\[
  \sum_{\ell > L}\frac{\ell_0\,h_T(\ell)}{2\sinh(\ell/2)} = \Theta_B(T) - I(T) - \sum_{\ell \le L}\frac{\ell_0\,h_T(\ell)}{2\sinh(\ell/2)}.
\]
Termwise, for $\ell \ge L$,
\begin{equation}\label{eq:ratio}
\begin{aligned}
  \frac{|\psi_T'(\ell)|\,\ell/k}{\ell_0 h_T(\ell)/(2\sinh(\ell/2))} &\le 2 + \frac{(1 + \coth(L/2))(U+W)(L)}{2g(L)}, \\
  \frac{\psi_T(\ell)/k}{\ell_0 h_T(\ell)/(2\sinh(\ell/2))} &\le \frac{(U+W)(L)}{L\,g(L)},
\end{aligned}
\end{equation}
with $U, W, g$ as in~\eqref{eq:psi} and Lemma~\ref{lem:psi}, because $U/g$, $W/g$ and $\coth$ decrease.
This bounds $\sum_{\ell > L}|\psi_T'(\ell)|\ell/k$ and $\sum_{\ell > L}\psi_T(\ell)/k$ by explicit multiples of the geodesic tail at time $T$.

\emph{The budget $\beta(T)$.}
For $T \in \{2, 5/2, 3\}$, $\beta(T)$ is the sum of the explicit part of $P_T(B)$ up to length $13$, the tail bound and~\eqref{eq:Sbound}.
The values for $T = 3/2$, $5/4$ and $1$ are obtained in turn from $T_0 = 5/2$, $3/2$ and $5/4$: for $T < T_0$, differentiating Lemma~\ref{lem:split} in $T$ and using~\eqref{eq:heat} gives
$\beta_B(T) = \beta_B(T_0) - \log(T_0/T) + \int_T^{T_0}I(t)\,dt/t$ for $\beta_B = P_T(B) + S_T(B)$; since $I(t)/t$ is convex, the trapezoidal rule bounds this integral from above.
The values used are given in Table~\ref{tab:beta}.

\begin{table}[ht]
\centering
\begin{tabular}{ccccccc}
\toprule
$T$ & $1$ & $5/4$ & $3/2$ & $2$ & $5/2$ & $3$ \\
\midrule
$\beta(T)$ & $0.156085$ & $0.239779$ & $0.336202$ & $0.527766$ & $0.701528$ & $0.855580$ \\
\bottomrule
\end{tabular}
\caption{Certified upper bounds for $P_T(B) + S_T(B)$ (rounded up in the last digit).}\label{tab:beta}
\end{table}

All quantities in this subsection are computed in outward-rounded fixed-point interval arithmetic on integers ($256$ fractional bits unless stated otherwise), with $\exp$, $\log$, $\erfc$ and $\pi$ evaluated by series with explicit remainders.

\section{The Hessian at the Bolza surface}\label{sec:local}

\subsection{Symmetry}\label{subsec:symmetry}
The orientation-preserving isometry group of $B$ has order $48$ and contains $\iota_B$; together with the orientation-reversing isometries it has order $96$.
The function $G$ is invariant under all isometries, so $dG(B)$ and $\Hess G(B)$ are invariant forms on $T_B\cT_2$.

The tangent space $T_B\cT_2$ is the space of holomorphic quadratic differentials $H^0(2K) = \mathrm{Sym}^2H^0(K)$, on which $\iota_B$ acts trivially.
As a real representation of $\Isom^+(B)/\langle\iota_B\rangle \cong S_4$ it is $V \oplus iV$, where $V$ is an absolutely irreducible three-dimensional rotation representation (possibly twisted by the sign character).
The antipodal map $a$ of $Y_B$, the regular octahedron, lifts to an antiholomorphic isometry of $B$ that is central modulo $\iota_B$; it acts antilinearly on $T_B\cT_2$ with square $1$, so $T_B\cT_2 = T_+ \oplus T_-$, the eigenspaces of $a$ for $\pm1$, each of dimension three.
These are irreducible and inequivalent representations of the full isometry group (they are distinguished by the action of $a$), and neither contains invariant vectors.
Hence $dG(B) = 0$ and, by Schur's lemma,
\begin{equation}\label{eq:schur}
  \Hess G(B) = \kappa_+ N_+ + \kappa_- N_-
\end{equation}
with $N_\pm$ fixed positive definite forms on $T_\pm$ and $\kappa_\pm \in \RR$.
The same decomposition is \cite[Lemma~1]{dO26}, after \cite{Speagle26}.

\subsection{Two families}
Let $F$ be the octagon of Section~\ref{subsec:atB}, with vertex $v$.
The Weierstrass points of $B$ are $0$, the four side midpoints $m_0,\dots,m_3$ and the vertex $v$, and $Y_B$ is cut into the eight triangles $(0, m_k, m_{k+1})$ and $(v, m_k, m_{k+1})$, $k = 0,\dots,3$, where $m_4 = -m_0$ is identified with $m_0$.
We deform $Y_B$ by changing these triangles, keeping the cone angles $\pi$ at the six vertices; the surface $X_t$ is the double cover of the deformed $Y_t$ branched over the six vertices.
Equivalently $\Gamma_{X_t}$ is generated by $g_k(t) = \rho_{m_k(t)}\rho_0$, where $m_k(t)$ is a point at distance $r_k(t)$ from $0$ in direction $\theta_k(t)$.
\begin{itemize}
  \item \emph{Family A:} $\theta_k = k\pi/4$ and $\tanh(r_k/2) = (\sqrt2 - 1)^{1/2}e^{(-1)^k t}$.
  The angles at $0$ and $v$ stay $\pi/4$, the triangles at $v$ are congruent to those at $0$ with even and odd indices exchanged, and since $\tanh(r_0/2)\tanh(r_1/2)$ is constant, every triangle keeps area $\pi/4$; so the angles at each $m_k$ add up to $\pi$.
  \item \emph{Family B:} $\theta_k = k\pi/4 + (-1)^k t$, all $r_k = r(t)$ with $\cosh^2 r = \cot(\pi/8 + t)\cot(\pi/8 - t)$.
  The angles at $0$ and $v$ alternate between $\pi/4 \pm 2t$, the base angles $b_\pm$ of the isosceles triangles satisfy $\tan b_+\tan b_- = 1$, and again the angles at each $m_k$ add up to $\pi$.
\end{itemize}
The rotation by $\pi/4$ about $0$ maps $X_t$ to $X_{-t}$ in both families, so the velocities $v_A$, $v_B$ at $t = 0$ (nonzero, since $r_0$, respectively $d(m_0,m_1)$, changes to first order) lie in the $(-1)$-eigenspace $E$ of this rotation.
It acts on $T_B\cT_2$ with order four, and in each of $T_+$, $T_-$ its $(-1)$-eigenspace has dimension at most one (in the rotation representation of $S_4$ an element of order four has eigenvalues $1, \pm i$, and the sign twist changes $1$ to $-1$).
Since the rotation commutes with $a$, $E = (E\cap T_+) \oplus (E \cap T_-)$, so $\dim E \le 2$.
The reflection $\sigma$ in the line through $0$ and $m_0$ normalizes the rotation and commutes with $a$ modulo $\iota_B$; it fixes $v_A$ and negates $v_B$.
So $v_A$, $v_B$ are independent, $E$ is a plane, and its two $\sigma$-eigenlines $\RR v_A$, $\RR v_B$ are the $\sigma$-stable lines $E\cap T_\pm$.
Hence $v_A$ and $v_B$ lie in different summands $T_\pm$.
At a critical point the second derivative of $G$ along a curve depends only on its velocity, so by~\eqref{eq:schur}:

\begin{lemma}\label{lem:twonumbers}
$\Hess G(B)$ is positive definite if and only if $\frac{d^2}{dt^2}G(X_t)\big|_{t=0} > 0$ for family A and for family B.
\end{lemma}

\subsection{The three parts of the second derivative}
Fix $T = 7/2$ and $L = 11$, and write $\delta^2 f = f(h) + f(-h) - 2f(0)$ for a function $f$ of the family parameter.
By Lemma~\ref{lem:split}, $\delta^2 G = \delta^2 P_{T,\le L} + \delta^2 P_{T,>L} + \delta^2 S_T$, where $P_{T,\le L}$ is the sum over the classes with $\ell \le L$ at $B$, followed through the deformation.

\emph{(i) Explicit part.}
In both families the generators $g_k(t)$ have exact second-order jets at $t = 0$ in the ring of Section~\ref{subsec:atB}, so every class has an exact $2$-jet of $\cosh(\ell/2)$ in $\ZZ[\sqrt2]$.
The enumeration of Section~\ref{subsec:atB} for $L = 11$ gives $6268$ oriented classes (with powers); the program checks that the jets are class functions.
The second derivative $\sum (\psi_T''\,\ell'^2 + \psi_T'\,\ell'')/k$ is then evaluated in interval arithmetic.

\emph{(ii) Long geodesics.}
For complex $t$, let $f_t\colon Y_B \to Y_t$ be the map that is the identity in normalized barycentric coordinates on each triangle (on the hyperboloid model, $x = \sum s_iA_i/|\sum s_iA_i|$ for a triangle with vertices $A_i$); it is continuous across edges and lifts to $B \to X_t$.
The pulled-back metric $g_t$ is a rational function of the Gram matrix of the vertices, hence holomorphic in $t$.
Let $\eta_g(\rho)$ bound $|g_t(u,u)/g_0(u,u) - 1|$ for all $|t| = \rho$, all points and all tangent vectors.
For a class $\gamma$ with geodesic $c$ on $B$, its length at $t = \pm h$ satisfies $\ell_\gamma(\pm h) \le \int_c \sqrt{q(\pm h)}\,ds \le \ell_\gamma(0) + \frac12\int_c (q(\pm h) - 1)\,ds$, where $q(t) = g_t(\dot c,\dot c)/g_0(\dot c,\dot c)$ is holomorphic with $|q - 1| \le \eta_g(\rho)$ on $|t| = \rho$.
By Cauchy's estimate $|q''(0)| \le 2\eta_g(\rho)/\rho^2$, so $\delta^2\ell_\gamma \le (\eta_g(\rho)/\rho^2)\,\ell_\gamma h^2(1 + o(1))$ uniformly in $\gamma$.
Since $\psi_T$ is decreasing and convex, $\delta^2\psi_T(\ell_\gamma) \ge \psi_T'(\ell_\gamma)\,\delta^2\ell_\gamma$, and
\[
  \delta^2 P_{T,>L} \ge -\frac{\eta_g(\rho)}{\rho^2}\,h^2\sum_{\ell > L}\frac{|\psi_T'(\ell)|\,\ell}{k}\,(1 + o(1)).
\]
The sum is bounded by~\eqref{eq:ratio} and the geodesic tail of Section~\ref{subsec:atB}.

\emph{(iii) Spectral part.}
Let $\eta_A(\rho)$ and $\eta_J(\rho)$ bound, for $|t| \le \rho$, the relative deviation of the pulled-back Dirichlet form and of the area density from those of $B$.
Restricted to functions of mean zero for $g_0$ (the area $4\pi$ is the same for all $t$), the reciprocals $1/\lambda_j(t)$, $j \ge 1$, are the eigenvalues of $K_t = (I + E_t)^{-1}A_0^{-1/2}Q_tA_0^{-1/2}$, where $A_0 = \Delta_B$, $\|E_t\| \le \eta_A$ in the Dirichlet norm and $\|Q_t - I\| \le e := \eta_J + \eta_J^2/(1 - \eta_J)$ for the mass form reduced by the constants.
The eigenvalues have $|\arg\lambda_j(t)| \le \theta := \arcsin\eta_A + \arcsin e$, so $|E_1(T\lambda_j(t))| \le E_1(T\cos\theta\,|\lambda_j(t)|)$.
The function $\phi(m) = E_1(T\cos\theta/m)$ satisfies that $\phi(e^x)$ is increasing and convex, and the singular values of $K_t$ are at most $(1 + e)/((1 - \eta_A)\lambda_j(0))$; by the Weyl--Horn inequalities \cite{GK69},
\[
  \sum_{j\ge1}|E_1(T\lambda_j(t))| \le \sum_{j \ge 1}E_1(T_e\lambda_j(0)) \le \frac{\Theta_B(T_e) - 1}{\lambda_-\,T_e}, \qquad T_e = \frac{T\cos\theta\,(1 - \eta_A)}{1 + e}.
\]
The series converges uniformly on $|t| < \rho$, and its sums over groups of eigenvalues separated from the rest are holomorphic (Riesz projections \cite{Kato95}), so $S_T(t)$ is holomorphic there and $|S_T''(0)| \le 2\rho^{-2}(\Theta_B(T_e) - 1)/(\lambda_-T_e)$.

The distortion bounds $\eta_g$, $\eta_A$, $\eta_J$ are computed in interval arithmetic for complex $t$ on the circle $|t| = \rho$ (the maximum principle reduces the disk to the circle, and conjugation symmetry to a half circle), on a grid of $80$ to $120$ subdivisions of the triangle and $48$ to $64$ arcs.

\subsection{Result}
\begin{proposition}\label{prop:local}
With $T = 7/2$ and $L = 11$,
\[
  \frac{d^2G}{dt^2}(0) \ge 2.9067 \ \text{(family A)}, \qquad \frac{d^2G}{dt^2}(0) \ge 5.3374 \ \text{(family B)}.
\]
\end{proposition}

\begin{proof}
The certificate gives the values in Table~\ref{tab:local}.
For both families $\Theta_B(3/2) - 1 \le 0.011340$, so $\lambda_- = 2.9863$, and $\sum_{\ell > 11}|\psi_T'(\ell)|\ell/k \le 0.0074673$.
\end{proof}

\begin{table}[ht]
\centering
\begin{tabular}{lcccc}
\toprule
family & explicit part (i) & long geodesics (ii) & spectral part (iii) & lower bound \\
\midrule
A & $4.526726$ & $-1.2227$ ($\eta_g/\rho^2 \le 163.8$) & $-0.3974$ ($\rho = 1/100$) & $2.9067$ \\
B & $7.127225$ & $-1.4793$ ($\eta_g/\rho^2 \le 198.1$) & $-0.3106$ ($\rho = 1/100$) & $5.3374$ \\
\bottomrule
\end{tabular}
\caption{Lower bounds for the second derivative of $G$ along the two families at $B$. In (ii) the better of $\rho = 1/10$, $3/20$ is used; in (iii) $\eta_A \le 0.137$, $\eta_J \le 0.028$.}\label{tab:local}
\end{table}

\begin{proof}[Proof of Theorem~\ref{thm:local}]
By Lemma~\ref{lem:twonumbers} and Proposition~\ref{prop:local}, $\Hess G(B)$ is positive definite and $dG(B) = 0$.
So $B$ is a strict local minimum of $G$ on $\cT_2$, that is, a strict nondegenerate local maximum of $\detp$.
The mapping class group acts properly discontinuously on $\cT_2$, so the image of a small neighbourhood of a lift of $B$ is a neighbourhood of $B$ in $\cM_2$ on which $\detp < \detp_B$ away from $B$.
\end{proof}

\section{Reduction of the global problem to a compact chart}\label{sec:reduction}

\subsection{Short geodesics}\label{subsec:thin}
\begin{lemma}\label{lem:thin}
If $X$ has a closed geodesic of length at most $p_0 = 471/256 = 1.8398\ldots$, then $G(X) > G(B)$.
\end{lemma}

\begin{proof}
Apply~\eqref{eq:lower} with $T = 1$ to the two orientations of that geodesic: $2\Phi_1(p_0) - \beta(1) > 0.0025$, and $\Phi_1$ is decreasing.
\end{proof}

\begin{lemma}\label{lem:sep}
If $\sys(X) > p_0$ and $X$ has a separating simple closed geodesic $\delta$ of length at most $2278/512 = 4.4492\ldots$, then $G(X) > G(B)$.
\end{lemma}

\begin{proof}
The geodesic $\delta$ cuts $X$ into two one-holed tori.
In each, choose three simple closed geodesics with traces $x, y, z$ ($= 2\cosh(\ell/2)$), pairwise intersecting once; by the Fricke trace identity
$x^2 + y^2 + z^2 - xyz = \kappa := 2 - 2\cosh(\ell(\delta)/2)$.
While $2z > xy$ for the largest trace $z$, replace $z$ by the other root $xy - z$; this lowers a length, so by discreteness of the length spectrum the process stops at a triple with $x \le y \le z \le xy/2$.
Then $z$ is the smaller root $z(x,y)$ of the quadratic, and $y \le z$ forces $(x - 2)y^2 \le x^2 - \kappa$.
For fixed $(x,y)$, $z$ increases with $\ell(\delta)$, and $z$ decreases in $x$ and in $y$ (because $yz > 2x$, $xz > 2y$ and $2z < xy$).
The program covers the admissible $(x,y)$ by boxes of size $1/64 \times 1/32$; on each box, $\Phi_T$ of the three lengths is bounded below at the upper corner, with $z$ bounded above by the smaller root at the lower corner and $\ell(\delta) = 2278/512$ (or by $xy/2$ if that root is not real).
With these six geodesics and $\delta$, each with both orientations, and $T = 3/2$, the right-hand side of~\eqref{eq:lower} exceeds $0.2068$ on every box.
\end{proof}

\subsection{The chart}\label{subsec:chart}
By Gendulphe \cite{Gen11} (see \cite[Part~II, Introduction]{Gen06} for this statement), every closed hyperbolic surface of genus two has a pants decomposition whose cuffs have length at most $B_2$, where $\cosh(B_2/12)$ is the unique root greater than $1$ of $32x^5 - 32x^4 - 24x^3 + 24x^2 - 1$; numerically $B_2 = 4.44570\ldots < 2278/512$.
By Lemmas~\ref{lem:thin} and~\ref{lem:sep} we may assume that $\sys(X) > p_0$ and that no cuff of such a decomposition separates.
Then the three cuffs $C_1, C_2, C_3$ are nonseparating, and they bound two pairs of pants $P$ and $\iota_X(P)$; the involution $\iota_X$ maps each cuff to itself, acting on it as a reflection with two fixed points \cite[Lemma~10.1]{Xu26}.
So $Y = X/\langle\iota_X\rangle$ is the pair of pants $P$ with each boundary circle folded by a reflection.
Let $d_i = \ell(C_i)/2$; then $471/512 < d_i \le 2278/1024$.
Orient $C_i$ with $P$ on its right, and measure positions on $C_i$ from the foot of the seam (the common perpendicular) to $C_{i+1}$, indices modulo $3$; the seam to $C_{i+2}$ has its foot at position $d_i$.
The fixed points of $\iota_X$ on $C_i$ are at positions $t_i$ and $t_i + d_i$ for a unique $t_i \in [0, d_i)$.
The parameters $x = (d_1,d_2,d_3,t_1,t_2,t_3)$ determine $Y$, hence $X$.

A permutation of the labels of the cuffs keeps every $t_i$: a transposition reverses the cyclic order, which exchanges the two seam feet on each cuff, at distance $d_i$, and this does not change the pair $\{t_i, t_i + d_i\}$ modulo $2d_i$.
Replacing $X$ by its mirror image, which is isometric to $X$ by an orientation-reversing isometry and has the same spectrum, replaces every $t_i$ by $d_i - t_i$ modulo $d_i$.
Hence every surface not covered by Lemmas~\ref{lem:thin} and~\ref{lem:sep} has the spectrum of a surface with parameters in
\begin{equation}\label{eq:domain}
  \cD = \bigl\{942/1024 \le d_1 \le d_2 \le d_3 \le 2278/1024,\ 0 \le t_1 \le d_1/2,\ 0 \le t_2 \le d_2,\ 0 \le t_3 \le d_3\bigr\}.
\end{equation}
The Bolza surface is the point $x_B = (r_0,r_0,r_0,\tau,\tau,\tau)$ with $\cosh r_0 = 1 + \sqrt2$ and $\cosh^2\tau = 2(3 + \sqrt2)/7$.

\subsection{Closed geodesics as cyclic words}\label{subsec:words}
The orbifold group $\Gamma_Y$ is the fundamental group of the tree of groups with the free group $\pi_1(P)$ in the centre and the infinite dihedral groups $D_j = \langle e_j, c_j\rangle$ at the three leaves, amalgamated over the cuff groups $\langle c_j\rangle$; here $c_j$ is the translation by $2d_j$ along a lift of $C_j$ and $e_j$ the half-turn about the lift of the fixed point at position $t_j$.
An \emph{arc} is a nontrivial double coset $\langle c_j\rangle g\langle c_k\rangle$ in $\pi_1(P)$, that is, a homotopy class of paths in $P$ from $C_j$ to $C_k$ relative to the boundary.
The cuff groups are malnormal in $\pi_1(P)$, so these double cosets have trivial stabilizers.
By the normal form theorem \cite[Chapter~I, \S 1.2]{Ser80} and the conjugacy theorem for amalgamated products \cite[Chapter~IV, Theorem~2.8]{LS77}, the conjugacy classes of $\Gamma_Y$ that cross the cuffs correspond bijectively to cyclic sequences $((g_1,m_1),\dots,(g_n,m_n))$ of arcs $g_i$ from $C_{j_i}$ to $C_{k_i}$, $k_i = j_{i+1}$, and integers $m_i$, where the cuff at the end of $g_i$ is crossed by $e_{k_i}c_{k_i}^{m_i}$.
Let $\chi\colon \Gamma_Y \to \{\pm1\}$ be the character with kernel $\Gamma_X$; such a class has $\chi = (-1)^n$.
If $n$ is even, a primitive class of $\Gamma_Y$ lies in $\Gamma_X$ and splits into two classes of $\Gamma_X$, both primitive; if $n$ is odd, its square gives one primitive class of $\Gamma_X$ of twice the length.
A closed geodesic inside $P$ that is not a cuff gives one class in $P$ and one in $\iota_X(P)$; each cuff gives one unoriented geodesic of $X$.
Counting both orientations gives the weights $2$ or $4$ with which the words enter~\eqref{eq:lower}.

\emph{Traces.}
Let $A(s) = \diag(e^{s/2}, e^{-s/2})$.
An arc $g$ from $C_j$ to $C_k$ has a matrix $M_g \in \SL_2(\RR)$ in frames at the seam feet on $C_j$ and $C_k$, and the class of a cyclic sequence has half-trace
\begin{equation}\label{eq:trace}
  y = \tfrac12\Bigl|\tr\prod_{i=1}^n M_{g_i}A(-2t_{k_i} - 2m_id_{k_i})\Bigr|, \qquad \ell_Y = 2\arcosh y,
\end{equation}
where $\ell_Y$ is the length in $Y$; the length in $X$ is $\ell_Y$ if $n$ is even and $2\ell_Y$ if $n$ is odd.
For a seam from $C_j$ to $C_k$, with $l$ the third index, the right-angled hexagon formula gives $M$ up to a factor $A(d_j)$ or $A(d_k)$ as
\[
  (\sinh d_j\sinh d_k)^{-1/2}\begin{pmatrix}\sqrt{p_0p_l} & \sqrt{p_jp_k}\\ \sqrt{p_jp_k} & \sqrt{p_0p_l}\end{pmatrix},
  \qquad p_0 = \cosh\tfrac{d_1+d_2+d_3}{2}, \quad p_i = \cosh\Bigl(\tfrac{d_1+d_2+d_3}{2} - d_i\Bigr),
\]
since $\cosh^2(s/2) = p_0p_l/(\sinh d_j\sinh d_k)$ and $\sinh^2(s/2) = p_jp_k/(\sinh d_j\sinh d_k)$ for the seam length $s$.
Every arc is a composition of seams and turns around cuffs, and composing in exact arithmetic gives
\begin{equation}\label{eq:arcmatrix}
  M_g = (\sinh d_j\sinh d_k)^{-1/2}\Bigl(r_{ab}(e^{d_1/2},e^{d_2/2},e^{d_3/2})\prod_{s\in S_{ab}}\sqrt{p_s}\Bigr)_{a,b=1,2},
\end{equation}
where each $r_{ab}$ is a Laurent polynomial with positive rational coefficients and $S_{ab} \subset \{0,1,2,3\}$.
The archive contains $192$ arcs, $13$ closed words inside $P$, and two lists of words (cuffs, closed words in $P$ and cyclic sequences): $4320$ words for the cover and $4266$ words for the neighbourhood of $B$ in Section~\ref{sec:cover}.
A separate program checks in exact rational arithmetic that every tabulated arc is the composition of seams and turns that it claims, that all its coefficients are positive and that reversal of an arc is transposition; it checks that arcs with the same ends are distinct double cosets (their perpendicular lengths or the positions of their feet differ at a generic point), that the words are composable, primitive, pairwise distinct up to rotation and reversal, and carry the right weights, and that the second list reproduces, level by level, the exact counts of Section~\ref{subsec:atB} for all primitive classes of length at most $12$ at $B$ (lengths matched in floating point, with distinct levels more than $10^{-4}$ apart).
Distinct classes at $B$ are distinct classes of the marked surface group, hence distinct at every point of the chart.

\subsection{Convexity}
\begin{lemma}\label{lem:logconvex}
For every word of Section~\ref{subsec:words}, $\log y$ is a convex function of $x = (d,t)$ on $\{d_1,d_2,d_3 > 0\}$.
\end{lemma}

\begin{proof}
Exponentials of linear forms are log-linear; $\log\cosh$ of a linear form and $-\log\sinh d_i$ are convex.
Products of nonnegative powers of log-convex functions and sums of log-convex functions are log-convex.
By~\eqref{eq:arcmatrix} every entry of every $M_g$ is a sum of such products; so are the entries of the products in~\eqref{eq:trace}, whose factors $A(\cdot)$ have log-linear entries, and so is the trace, a sum of positive terms.
The half-trace of a closed word in $P$ is a Laurent polynomial in $e^{d_i/2}$ with positive coefficients, and that of a cuff is $\cosh d_i$.
\end{proof}

\begin{lemma}\label{lem:convexv}
As a function of $v = \log y$, with $\ell = 2\arcosh e^v$ or $4\arcosh e^v$, $\Phi_T(\ell)$ is convex and decreasing.
\end{lemma}

\begin{proof}
$\ell$ is increasing and concave in $v$, and $\Phi_T$ is decreasing and convex in $\ell$ (Lemma~\ref{lem:psi}).
\end{proof}

So for any points $v^0_w$ and slopes $a_w = -\frac{d}{dv}\Phi_T(v^0_w) \ge 0$,
\begin{equation}\label{eq:vertex}
  \sum_{w}\Phi_T(v_w(x)) \ge \sum_w\bigl(\Phi_T(v^0_w) + a_wv^0_w\bigr) - \sum_w a_w v_w(x),
\end{equation}
and $\sum_w a_w v_w(x)$ is convex in $x$; on a box its maximum is attained at one of the $64$ vertices.
By Corollary~\ref{cor:lower}, the right-hand side of~\eqref{eq:vertex} minus $\beta(T)$, evaluated at the worst vertex, is a lower bound for $G - G(B)$ on the whole box.

\section{The neighbourhood of the Bolza surface and the cover}\label{sec:cover}

\subsection{The neighbourhood}
Let $C_e(x)$, $e = 1,\dots,12$, be the half-traces of the twelve systoles of $B$, followed through the chart; $C_e(x_B) = 1 + \sqrt2$.
They are the edges of the regular octahedron $Y_B$: each systole of $B$ is the double cover of an edge of $Y_B$, and $\cosh$ of the edge length is $C_e$.
Let $\mathsf{G}$ be the $12 \times 6$ Jacobian of $(C_e)$ at $x_B$ and $M$ a fixed upper triangular real $6\times6$ matrix (in the archive), computed so that $M^{\mathsf T}\mathsf G^{\mathsf T}\mathsf GM$ is close to the identity; only the definition of $P$ below is used.
Put $P(x) = |M^{-1}(x - x_B)|$ and $\cN = \{x : P(x) \le P_0\}$, $P_0 = 1/20$.
All derivatives below are taken in the coordinates $\xi = M^{-1}(x - x_B)$.

Fix $T = 13/4$ and let $\cW$ be the set of all primitive oriented classes of length at most $12$ at $B$, $15220$ classes, given by the second word list; their powers of length at most $12$ at $B$ are included in $P_\cW$, and all other classes form $P_{\rm rest}$.
Then $G = C_2(T) + P_\cW + P_{\rm rest} + S_T$, and each of $P_\cW$, $P_{\rm rest}$, $S_T$ is invariant under the isometries of $B$ (the sets of classes are), so each has zero gradient at $x_B$ (Section~\ref{subsec:symmetry}).

\emph{(i) The explicit part.}
$P_\cW(x) - P_\cW(x_B) \ge \frac{h}{2}P^2 - \frac{k_3}{6}P^3 - \frac{k_4}{24}P^4$ on $\cN$, where $h$ is a lower bound for the smallest eigenvalue of $\Hess P_\cW(x_B)$, $k_3$ an upper bound for the Frobenius norm of the third derivative at $x_B$ and $k_4$ for the Frobenius norm of the fourth derivative on $\cN$.
They are computed by multivariate Taylor arithmetic of order four in double-precision interval arithmetic with outward rounding: the arc matrices~\eqref{eq:arcmatrix} and~\eqref{eq:trace} are evaluated as Taylor polynomials, and $\Phi_T$ as a function of $y$ is enclosed on cells of ratio $1 + 1/600$ by Taylor coefficients computed in ball arithmetic.
For $k_4$ the coordinate box around $\cN$ is cut into $5^6$ cells; the cyclic relabelling of the cuffs fixes $x_B$ and preserves $P$ and $\cW$, so one cell per orbit suffices, and $3285$ cells meet $\cN$.
A separate program checks that every part of this computation is present and recounts the cells independently.
The results are $h \ge 0.0244296$, $k_3 \le 0.162326$, $k_4 \le 39.668$.

\emph{(ii) Complex displacements of the systoles.}
Expanding $1/\sinh d = 2\sum_{n\ge0}e^{-(2n+1)d}$ in~\eqref{eq:arcmatrix} and~\eqref{eq:trace} and pairing the square roots, we write each $C_e$ as a series $\sum_\lambda c_\lambda e^{\lambda\cdot x}$ with positive coefficients.
For $\delta = x - x_B$ and complex $s$, using $|e^a - 1 - a| \le e^{|a|} - 1 - |a| \le 2(\cosh a - 1)$ for real $a$,
\[
  |C_e(x_B + s\delta) - C_e(x_B) - s\,\mathsf G_e\delta| \le C_e(x_B + |s|\delta) + C_e(x_B - |s|\delta) - 2C_e(x_B) \le k_C|s|^2P^2
\]
for $|s|P \le P_C$, where $k_C$ is the largest eigenvalue of the Hessians of the $C_e$ at $x_B$ plus $P_C^2/12$ times a bound for their fourth derivatives on $\{P \le P_C\}$: $k_C \le 0.406$ for $P_C = 0.15$ and $k_C \le 0.509$ for $P_C = 0.35$.

\emph{(iii) Long classes.}
Triangulate $Y_B$ into its eight equilateral triangles; for $x$ near $x_B$ the same combinatorial triangulation of $Y_x$ has edge lengths $\arcosh C_e(x)$, and the barycentric maps of Section~\ref{sec:local} give metrics $g_s$ on $B$ for $x = x_B + s\delta$, holomorphic in $s$.
For a triangle whose three Gram entries are perturbed by a complex vector of Euclidean norm at most $\varepsilon$, the relative distortion of the metric is at most $\eta_g(\varepsilon)$; this bound is computed in interval arithmetic on a grid of the triangle, and it is convex in $\varepsilon$ with $\eta_g(0) = 0$.
For a class $\gamma \notin \cW$ with geodesic $c$ on $B$, as in Section~\ref{sec:local}, $\ell_\gamma(x) \le \ell_\gamma(x_B) + \frac12\int_c(q(1) - 1)\,ds$ with $q(s) = g_s(\dot c,\dot c)/g_0(\dot c,\dot c)$.
Write $q(1) - 1 = q'(0) + \rho_\gamma$.
The terms $\frac12\int_c q'(0)\,ds$ are the first variations of the lengths, and their sum with the weights $|\psi_T'(\ell)|/k$ is the derivative of $-P_{\rm rest}$ along $\delta$, which vanishes.
For the remainder, Cauchy's estimate on $|s| = R$ gives $|\rho_\gamma| \le \sup_{|s| = R}|q(s) - 1|/(R(R-1))$.
Take $R = \rho/P$.
Let $\mu_3$ be the largest eigenvalue of the Gram matrix of the gradients (in the coordinates $\xi$) of the three edges of a triangle; it equals $3/4$ up to $10^{-8}$.
By (ii), on $|s| = R$ the edge perturbation of a triangle $\tau$ has norm at most $\varepsilon_\tau = R|(\mathsf G\delta)_\tau| + \sqrt3 k_CR^2P^2 \le e_0 := \sqrt{\mu_3}\,\rho + \sqrt3 k_C\rho^2$.
The measure $\sum_\gamma (|\psi_T'(\ell_\gamma)|/k)\,ds_\gamma$ on the unit tangent bundle of $B$, summed over $\gamma \notin \cW$, is invariant under the isometries of $B$, which act transitively on the eight triangles; so each triangle carries one eighth of its total mass $\sum_{\ell>12}|\psi_T'(\ell)|\ell/k$, and the bound may be averaged over the triangles.
Each edge lies in two triangles, so $\frac18\sum_\tau|(\mathsf G\delta)_\tau| \le (\frac18\sum_\tau|(\mathsf G\delta)_\tau|^2)^{1/2} = P/2$, and $\eta_g(\varepsilon) \le (\eta_g(e_0)/e_0)\varepsilon$ for $\varepsilon \le e_0$.
Together,
\[
  P_{\rm rest}(x) - P_{\rm rest}(x_B) \ge -c_{\rm rest}P^2, \qquad
  c_{\rm rest} = \frac12\Bigl(\sum_{\ell>12}\frac{|\psi_T'(\ell)|\,\ell}{k}\Bigr)\frac{\eta_g(e_0)}{e_0}\,\frac{1/2 + \sqrt3k_C\rho}{\rho - P},
\]
for any $\rho \le P_C = 0.35$ with $\rho > 2P$, where the tail sum is at most $0.000913$ by~\eqref{eq:ratio}.

\emph{(iv) The spectral part.}
On the one hand $S_T(x) - S_T(x_B) \ge -S_T(x_B) \ge -1.9\cdot10^{-6}$ by~\eqref{eq:Sbound}.
On the other hand, as in Section~\ref{sec:local}(iii), $s \mapsto S_T(x_B + s\delta)$ is holomorphic for $|s| \le \rho/P$ and bounded there by $\mathcal S(\rho) = (\Theta_B(T_e) - 1)/(\lambda_-T_e)$, where $T_e$ is defined from the distortions $\eta_A$, $\eta_J$ at perturbation size $\sqrt{\mu_3}\rho + \sqrt3k_C\rho^2$ (with $P_C = 0.15$); since its derivative at $0$ vanishes, $S_T(x) - S_T(x_B) \ge -\mathcal S(\rho)P^2/(\rho(\rho - P))$.

\begin{proposition}\label{prop:N}
$G(x) > G(B)$ for every $x$ with $0 < P(x) \le 1/20$.
\end{proposition}

\begin{proof}
By (i)--(iv), $G(x) - G(B) \ge P^2\,m(P)$ with
\[
  m(P) = \frac h2 - \frac{k_3}{6}P - \frac{k_4}{24}P^2 - c_{\rm rest}(P) - \min\Bigl(\frac{S_T(x_B)}{P^2},\ \min_{\rho > 2P}\frac{\mathcal S(\rho)}{\rho(\rho-P)}\Bigr),
\]
where $\rho$ runs over $k/50$ in (iii) and over $k/400$ in (iv).
The program divides $(0, 1/20]$ into $60$ intervals and evaluates every loss at its worst endpoint, with $k_4 = 39.68$.
The smallest lower bound for $m$ is $0.000607$.
\end{proof}

\subsection{The cover}\label{subsec:cover}
\begin{proposition}\label{prop:cover}
$G(x) > G(B)$ for every $x \in \cD \setminus \cN$.
\end{proposition}

\begin{proof}
The program bisects the root box
\[
  [942/1024, 2278/1024]^3 \times [0, 1140/1024] \times [0, 2278/1024]^2 \supset \cD,
\]
first cyclically into $16321$ tasks (finer near $x_B$; the two tasks that contain $\cN$ are cut into $4096$ equal parts each), then adaptively; the coordinate to be halved is chosen by a heuristic that does not affect correctness.
Every leaf box is
\begin{enumerate}[label=(\alph*)]
  \item disjoint from $\cD$ ($d_1 > d_2$, $d_2 > d_3$, $t_1 > d_1/2$ or $t_i > d_i$ on the whole box), or
  \item contained in $\cN$, or
  \item certified: for one $T \in \{1, 5/4, 3/2, 2, 5/2, 3\}$, the bound~\eqref{eq:vertex} at the worst vertex, minus $\beta(T)$, is positive.
\end{enumerate}
In (c), the tangent points $v^0_w$ are the nodes $k/2048$ nearest to $\log y_w$ at the centre of the box, and the values $\Phi_T(v^0_w)$ (partial sums over powers up to length $14$) and slopes come from a table computed in ball arithmetic.
At the vertices, $\log y_w$ is bounded above relative to the centre through $\log(1 + q) \le q - q^2/2 + \dots + q^7/7$ ($q > -1$), or through a verified exponential.
The half-traces are computed in double precision from sums and products of positive numbers with a single subtraction $e^{d}-e^{-d}$, $d > 0.9$, so their relative error is below $10^{-12}$; the total rounding error of a leaf bound is at most $(3\cdot10^{-12} + 10^{-13}|v - v^0| + 6\cdot10^{-13}|v|)\sum_w a_w$, and $10^{-9}(1 + \sum_wa_w)$, which is larger, is subtracted from every bound before it is accepted.
The run evaluated the bound on $1{,}651{,}590$ boxes, of which $728{,}822$ were certified and the others were bisected; a further $157{,}169$ leaf boxes lie outside $\cD$ and $61{,}288$ inside $\cN$; no box failed, and the smallest accepted bound was $3.4\cdot10^{-12}$ after the subtraction.
A separate program checks from the log that every task and sub-task appears exactly once, that no box failed and that every bisection tree is complete (leaves $=$ splits $+ 1$).
\end{proof}

\subsection{Proof of Theorem~\ref{thm:global}}
Let $X$ be a closed hyperbolic surface of genus two with $G(X) \le G(B)$.
By Lemmas~\ref{lem:thin} and~\ref{lem:sep}, $\sys(X) > p_0$ and every separating simple closed geodesic is longer than $2278/512 > B_2$.
By Section~\ref{subsec:chart}, $X$ is isometric to the surface with parameters $x$ for some $x \in \cD$.
By Proposition~\ref{prop:cover}, $x \in \cN$, and by Proposition~\ref{prop:N}, $x = x_B$.
So $X$ is isometric to $B$.
\qed

\begin{remark}
The margins of the cover are small only because the bisection stops as soon as a bound is positive.
For comparison, the numerical values of \cite[\S\S 7.1, 7.2]{SU13} give $\log\detp_B - \log\detp_X = 0.0644\ldots$ for the surface $X$ with isometry group $D_6\times\ZZ_2$.
The slack in Proposition~\ref{prop:N} is small because the smallest eigenvalue of the Hessian of $P_\cW$ at $x_B$ in the coordinates $\xi$ is only $h \approx 0.0244$.
\end{remark}

\section{The Hessian at the Klein quartic}\label{sec:klein}

In this section we prove the second statement of Theorem~\ref{thm:global3}.
By \cite[Proposition~7.1]{Kal26}, $K$ is a critical point of $F$; this also follows from the absence of invariant covectors shown below.

\begin{proposition}\label{prop:khess}
The Hessian of $F$ at $K$ on $\cT_3$ is positive definite.
\end{proposition}

\subsection{Symmetry}
Let $\mathcal R = \langle A, r \mid A^2 = r^7 = (Ar)^3 = 1\rangle$ be the orientation-preserving $(2,3,7)$ triangle group, where $r$ is the rotation by one step about a vertex of the regular triangular tessellation of $\HH$ of valence seven and $A$ is the half-turn about the midpoint of an incident edge.
The assignment $r \mapsto (0123456)$, $A \mapsto (26)(45)$ defines a surjection onto a group $\mathcal G \cong \PSL_2(\FF_7)$ of order $168$ acting doubly transitively on seven letters; its kernel $\Gamma$ is torsion-free (the orders $2$, $3$, $7$ of the cone points are preserved), $\Gamma\backslash\HH$ has area $8\pi$ and $168$ automorphisms, so it is $K$, by the uniqueness of the Hurwitz surface of genus three.
Put $B = r^{-1}Ar$, $D = r^{-3}Ar^3$, $C = BDB^{-1}$ (in this section $B$ denotes this half-turn, not the Bolza surface); the images of $A, B, C$ generate the stabilizer $\mathcal H$ of the letter $0$, of order $24$ (a finite check).

The complex cotangent space $T^*_K\cT_3$, the holomorphic quadratic differentials on $K$, has dimension six.
A $\mathcal G$-invariant quadratic differential descends to the quotient sphere with at most simple poles at the three cone points, so there is none; an $\mathcal H$-invariant one descends to a sphere with four cone points, so the $\mathcal H$-invariants form a line.
The permutation representation of $\mathcal G$ on $\mathcal G/\mathcal H$ is the sum of the trivial representation and a real representation $\mathsf V$ of dimension six, which is absolutely irreducible because double transitivity makes its complex commutant two-dimensional; by Frobenius reciprocity the complex cotangent space is the complexification of $\mathsf V$.
So the real tangent space is $\mathsf V \oplus \mathsf V$ and has no invariant covector, and every $\mathcal G$-invariant real symmetric form on it is a symmetric $2\times 2$ matrix tensored with a fixed positive definite form on $\mathsf V$.
Since $\dim \mathsf V^{\mathcal H} = 1$, such a form is positive definite as soon as its restriction to the two-dimensional $\mathcal H$-fixed subspace is; no diagonalization of the two copies of $\mathsf V$ is needed.

\subsection{A two-parameter family}
Put $u = 2\cos(\pi/7)$, the root near $1.802$ of $u^3 - u^2 - 2u + 1$.
For two half-turns let their \emph{pair trace} be $2\cosh$ of the distance between their centres.
At $K$ the pair traces of $(A,B)$, $(B,C)$, $(C,A)$ are $x = u^2 - 1$, $y = u + 1$, $z = u^2 + u - 2$: the distance $s$ from the rotation centre to an edge midpoint satisfies $\cosh s = 1/(2\sin(\pi/7))$, two midpoints $j$ steps apart have pair trace $2 + 4\sinh^2 s\sin^2(j\pi/7)$, which is $x, y, u^2$ for $j = 1,2,3$, and conjugating by $B$ turns $u^2$ into $xy - u^2$.
Let $(y,z)$ vary near these values and let $x$ be the smaller root of $x^2 + y^2 + z^2 - xyz = 3$.
The triangle $U$ with vertices $v_0, v_1, v_2$ and $\cosh$ of the side lengths $1 + a$, $1 + b$, $1 + c$ on the sides $01$, $02$, $12$, where $(a,b,c) = \frac23(y^2, x^2, z^2) - (2,2,2)$, exists, has Gram determinant $V^2 = 2ab + 2bc + 2ca + 2abc - a^2 - b^2 - c^2 = (4 + a + b + c)^2/3 > 0$, and has area $\pi/3$ (by $\tan(\mathrm{area}/2) = V/(4 + a + b + c)$).
The half-turns about the midpoints of its sides $01$, $12$, $20$ have the pair traces $x, y, z$; folding $U$ along them gives a sphere with three cone points of angle $\pi$ and one of angle $2\pi/3$, and by the polygon theorem $U$ tiles $\HH$ under $\Lambda = \langle A,B,C\rangle$, with $A^2 = B^2 = C^2 = (ABC)^3 = 1$.
At $K$, $\Lambda$ has index seven in $\mathcal R$, so it is the full inverse image of $\mathcal H$, and the kernel of $\Lambda \to \mathcal H$ gives marked deformations $K_{y,z}$ of $K$, glued from $24$ copies of $U$.
The lengths of $(BC)^{24}$ and $(CA)^{24}$ recover $y$ and $z$, so the family is a smooth embedded surface in $\cT_3$; its tangent plane at $K$ is $\mathcal H$-fixed, hence equal to the $\mathcal H$-fixed subspace.
So Proposition~\ref{prop:khess} follows once the Hessian of $F$ in the variables $(y,z)$ is positive definite at $K$.

\subsection{The estimate}
We use Lemma~\ref{lem:split} for $g = 3$.

\emph{(i) Classes.}
Take traceless lifts of the three half-turns to $\SL_2(\RR)$, normalized by $\tr(ABC) = 1$; a tile $gU$ is encoded by $(\tr g, \tr(gA), \tr(gB), \tr(gC))$, and all products are computed exactly in $\ZZ[u]$ with signs decided by integer enclosures of $u$ and $u^2$.
The tile $U$ lies in the ball of radius $R$, $\cosh R = 1.9$, about the midpoint of $B$.
A breadth-first search over tiles reaching $\cosh$ displacement $28N$, $N = 360$, contains every pair of tiles needed to write each element whose axis meets $U$ and whose length is at most $L = 2\arcosh N$ as $hk^{-1}$ with $h$, $k$ of the same image in $\mathcal H$; conjugation by the side half-turns connects all elements of a $\Lambda$-class whose axes meet $U$, and the image in $\mathcal H$ of the centralizer, read off from closed walks, gives the number of $\Gamma$-classes in each $\Lambda$-class.
There are $42504$ oriented classes of $\Gamma$ (with powers) of length at most $L = 13.16\ldots$, in $67$ length levels; the shortest have length above $3.8$, with multiplicities $42$ and $56$.

\emph{(ii) Metric bounds.}
For real $(y,z)$ moving with unit Euclidean speed, the normalized barycentric maps of $U$ satisfy, for the pulled-back metric $h$, the Dirichlet coefficient matrix $E$ and the area density $J$, the second-order bounds $h'' \le 114\,h$, $E'' \le 110\,E$ and $-(\log J)'' \le 5$, with uniform remainders; these follow from explicit bounds for the first and second derivatives of the Gram data, checked in exact and interval arithmetic.

\emph{(iii) One-sided spectral bound.}
For every $n$, take the first $n$ eigenfunctions of $K$ with positive eigenvalue and the constant as a trial space for the deformed surface.
By the Rayleigh--Ritz principle, $\sum_{j\le n}\log\lambda_j(t) \le \log\det A_t - \log\det M_t$, with equality at $t = 0$, where $A_t$ is the Dirichlet matrix of the $n$ eigenfunctions and $M_t$ the mass matrix including the constant (the constant has mass one for all $t$ since the area is fixed).
Concavity of $\log\det$ and (ii) give $\delta^2\log\det A_t \le n(110 + o(1))t^2$, and Jensen's inequality for the density ratio gives the corresponding bound for the mass, so $\sum_{j\le n}\delta^2\log\lambda_j \le n(120 + o(1))t^2$ uniformly in $n$.
Since $x \mapsto E_1(Te^x)$ is convex with derivative $-e^{-Te^x}$, summation by parts with the decreasing weights $e^{-T\lambda_j(0)}$ gives
\[
  \liminf_{t\to0}\frac{\delta^2 S_T}{t^2} \ge -120\bigl(\Theta_K(T) - 1\bigr).
\]
The same metric bound gives $\delta^2\ell_\gamma \le (57 + o(1))\ell_\gamma t^2$ for the transported length of every class, so the classes longer than $L$ cost at most $57\sum_{\ell > L}|\psi_T'(\ell)|\ell/k$.

\emph{(iv) Numbers.}
The first positive eigenvalue of $K$ has multiplicity eight \cite[Theorem~5.1]{FBP24}, so an upper bound $\Theta_K(7/4) - 1 \le \bar\Theta$ from the trace formula gives $\lambda_1(K) \ge -\log(\bar\Theta/8)/(7/4) > 2.677$.
At $T = 7/2$ the explicit part satisfies $\Hess P_{T,\le L} \succ \frac{7}{40}I_2$ (its entries are approximately $0.18295$, $0.03788$, $0.41494$), $\Theta_K(T) - 1 < 0.000682$ and $\sum_{\ell > L}|\psi_T'(\ell)|\ell/k < 0.000421$, so the Hessian of $F$ in $(y,z)$ is at least $\bigl(\frac{7}{40} - 120\cdot0.000682 - 57\cdot0.000421\bigr)I_2 \succ \frac1{16}I_2$.
This proves Proposition~\ref{prop:khess}.

\section{Genus three: conditions on a surface with large determinant}\label{sec:floor3}

Fix $\varepsilon = 4\cdot10^{-8}$.
In the rest of the proof a \emph{competitor} is a closed hyperbolic surface $X$ of genus three with
\begin{equation}\label{eq:competitor}
  F(X) \le F(K) + \varepsilon.
\end{equation}
We show that a competitor is $K$ or lies very close to $K$; the margin $\varepsilon$ yields the quantitative Theorem~\ref{thm:stab}.

\subsection{The trace formula with polynomial weights}
For an unoriented closed geodesic put $\omega(\ell) = \ell\,h_T(\ell)/\sinh(\ell/2)$ and $E(\ell) = (U + W)/(2\ell h_T(\ell))$ with $U$, $W$ as in~\eqref{eq:psi}, so that $\omega E = 2\psi_T$.
For a polynomial $p$ let $h_p(\lambda) = e^{-T\lambda}p(T\lambda)$, and define $R_p(\ell)$ by requiring that $\omega(\ell)R_p(\ell)/k$ be the total contribution of the two orientations of a class to the geometric side of the trace formula for $h_p$; $R_p$ is an explicit polynomial in $\ell^2$, obtained by applying $(-T)^j\partial_T^j$ to the heat kernel.
Subtracting the trace formula for $h_p$ from the splitting of Lemma~\ref{lem:split} gives, for every closed hyperbolic surface $X$ of genus three,
\begin{equation}\label{eq:modsplit}
  F(X) = C_p(T) + \sum_{j\ge1}g_p(T\lambda_j(X)) + \sum_{\gamma\ \mathrm{unoriented}}\frac{\omega(\ell_\gamma)}{k_\gamma}\bigl(E(\ell_\gamma) + R_p(\ell_\gamma)\bigr),
\end{equation}
where $g_p(x) = E_1(x) - e^{-x}p(x)$ and $C_p(T)$ is independent of $X$.
So a competitor satisfies
\begin{equation}\label{eq:budgetp}
  \sum_{j\ge1}g_p(T\lambda_j(X)) + \sum_{\gamma}\frac{\omega(\ell_\gamma)}{k_\gamma}\bigl(E + R_p\bigr)(\ell_\gamma) \le \beta_p + \varepsilon
\end{equation}
for every upper bound
\[
  \beta_p \ge P_T(K) + S_T(K) - 2\int_\RR r\tanh(\pi r)\,h_p\bigl(\tfrac14 + r^2\bigr)\,dr + p(0).
\]
We always choose $p$ with $e^{-x}p(x) \le E_1(x)$ for all $x > 0$, so that every spectral term is nonnegative.
This inequality is checked against a $12$-node Gauss--Laguerre lower bound for $e^xE_1(x) = \int_0^\infty e^{-u}/(x+u)\,du$, by exact polynomial positivity on dyadic intervals of $[0,64]$ and shifted coefficients on $[64,\infty)$.
The integral is evaluated by the trapezoidal rule with step $1/60$ on $|r| \le 10$, with two-sided bounds for the discretization error \cite[Theorem~5.1]{TW14} and for the omitted tail.
On the geometric side, positivity of $E + R_p - c$ on an interval is proved by bisection, with the tangent of the convex function $E$ at the midpoint and a Taylor bound for $R_p$, and on a half-line by the signs of the shifted coefficients of $R_p$.

Unless stated otherwise $T = 7/5$, and the polynomials, with rational coefficients, are listed in the archive.
For $b(t) = P_t(K) + S_t(K)$ the heat trace bounds of Section~\ref{sec:klein} give $b(7/5) < 0.131796$.
More precisely, $b'(t) = (1 - 2I(t))/t$ by~\eqref{eq:heat}, so
\begin{equation}\label{eq:simpson}
  b(T) = b(t_0) - \log(t_0/T) + 2\int_T^{t_0}I(t)\,\frac{dt}t, \qquad t_0 = \tfrac{11}4,
\end{equation}
and the composite Simpson rule bounds the integral from above because $I(t)/t$ is completely monotone; this gives $b(7/5) < 0.131705271$.

\begin{lemma}\label{lem:kfloor}
Every closed geodesic of a competitor is longer than $2.97$.
\end{lemma}

\begin{proof}
For a suitable $p$ of degree nine the certified bound $\beta_p$ satisfies $\beta_p + \varepsilon < 0.016823$.
If $X$ has a closed geodesic of length at most $1.6$, the plain splitting gives $F(X) - F(K) \ge 2\psi_T(1.6) - 0.131796 > \varepsilon$, a contradiction.
Otherwise all lengths are at least $1.6$.
The program shows $E + R_p \ge (\beta_p + \varepsilon)/\omega(2.97) + 10^{-6}$ on $[1.6, 2.97]$ and $E + R_p \ge 0$ on $[2.97,\infty)$.
Since $\omega$ decreases and a shortest closed geodesic is primitive, a systole of length in $[1.6,2.97]$ contradicts~\eqref{eq:budgetp}.
\end{proof}

\subsection{The first eigenvalue and separating geodesics}

\begin{lemma}\label{lem:distance}
Let $X$ be a closed hyperbolic surface of area $A$, and suppose that one of the following holds.
\begin{enumerate}[label=(\alph*)]
  \item $X$ has a simple closed geodesic of length $b$; put $\mathsf B = 2b$ and $u = 0$.
  \item Disjoint simple closed geodesics of total length $\mathsf B$ cut $X$ into two regions, each of them having all these geodesics as its boundary, and one region has area $uA$.
\end{enumerate}
Then for every nonconstant polynomial $q$ with $\int_0^1 q = 0$,
\[
  \lambda_1(X) \le \frac{\int_0^1\bigl((\mathsf B/A)^2 + (s-u)^2\bigr)q'(s)^2\,ds}{\int_0^1 q(s)^2\,ds}.
\]
\end{lemma}

\begin{proof}
In case (a) let $V(\rho)$ be the area of the set of points at distance at most $\rho$ from the geodesic; in case (b) consider one region and the distance to its boundary.
In normal coordinates up to the cut locus, $V'(\rho) = q_0(\rho)\cosh\rho$ almost everywhere, where $q_0 \le \mathsf B$ is nonincreasing, because each normal is counted until its cut time.
Hence $V(\rho) \ge q_0(\rho)\sinh\rho$ and $V'^2 \le \mathsf B^2 + V^2$.
Let $d$ be the distance function.
In case (a) put $s = V(d)/A$; in case (b) put $s = u - V(d)/A$ in the region of area $uA$ and $s = u + V(d)/A$ in the other one.
Then $s$ is a Lipschitz function on $X$ whose distribution with respect to normalized area is uniform on $[0,1]$, and $|\nabla s|^2 \le (\mathsf B/A)^2 + (s-u)^2$.
The function $q(s)$ has mean zero, and its Rayleigh quotient is at most the right-hand side.
\end{proof}

The comparison of $\lambda_1$ with such one-dimensional problems is in the spirit of Agol's refinement of Buser's inequality \cite{Ben13}.

\begin{lemma}\label{lem:fricke}
Let $\delta$ be the geodesic boundary of a hyperbolic one-holed torus.
There are three simple closed geodesics in its interior, pairwise intersecting once, whose traces $x \le y \le z$ (twice the hyperbolic cosine of half the length) satisfy
\begin{equation}\label{eq:fricke3}
  2\cosh(\ell(\delta)/2) = xyz - x^2 - y^2 - z^2 + 2, \qquad z \le xy/2.
\end{equation}
If every simple closed geodesic in the interior has length at least $a$, then with $C = \cosh(a/2)$
\begin{equation}\label{eq:handle}
  \cosh(\ell(\delta)/2) \ge 4C^3 - 6C^2 + 1.
\end{equation}
\end{lemma}

\begin{proof}
The first part is the reduction in the proof of Lemma~\ref{lem:sep}.
The right-hand side of~\eqref{eq:fricke3} increases with $z$ for $z \le xy/2$.
Lowering $z$ to $y$ gives $(x-2)y^2 - x^2 + 2$, which increases with $y$; lowering $y$ to $x$ gives $x^3 - 3x^2 + 2$, which increases with $x \ge 2$.
At $x = 2C$ this is $8C^3 - 12C^2 + 2$.
\end{proof}

\begin{proposition}\label{prop:floor3}
Let $X$ be a competitor.
Then $\lambda_1(X) > 1.86$, $\sys(X) > 3.09$, every separating simple closed geodesic of $X$ is longer than $9.49$, and disjoint simple closed geodesics that form the common boundary of two regions of equal area have total length greater than $10.12$.
\end{proposition}

\begin{proof}
We use three polynomials $p_1$, $p_2$, $p_3$ of degree nine, with $E + R_{p_i} \ge 0$ on $[2.97,\infty)$.
For $\Lambda > 0$, the program checks that $1 + x(p_i' - p_i) > 0$ on $[0,T\Lambda]$ for the values of $\Lambda$ below; then $g_{p_i}$ decreases there, and $\lambda_1(X) \le \Lambda$ implies that the spectral sum in~\eqref{eq:budgetp} is at least $g_{p_i}(T\Lambda)$.
All upper bounds for $\lambda_1$ come from Lemma~\ref{lem:distance} with explicit polynomials $q$ with rational coefficients, whose quotients are integrated exactly.

For $\Lambda = 1.86$, $g_{p_3}(T\Lambda) > \beta_{p_3} + \varepsilon$, so $\lambda_1(X) > 1.86$.
If geodesics as in the last claim had total length at most $10.12$, Lemma~\ref{lem:distance}(b) with $u = 1/2$ would give $\lambda_1(X) < 1.86$.

If $\sys(X) \le 3.09$, Lemma~\ref{lem:distance}(a) gives $\lambda_1(X) < 2.144$.
Then the geodesic sum in~\eqref{eq:budgetp} for $p_1$ is at most $\beta_{p_1} + \varepsilon - g_{p_1}(2.144\,T) < 0.010811$, but by Lemma~\ref{lem:kfloor} the systole has length in $[2.97,3.09]$, where $\omega(E + R_{p_1})$ exceeds this bound.

Let $\delta$ be a separating simple closed geodesic of length at most $9.49$.
By Gauss--Bonnet it cuts off a one-holed torus, a quarter of the area, and Lemma~\ref{lem:distance}(b) with $u = 1/4$ gives $\lambda_1(X) < 1.985$.
Since $\omega(E + R_{p_2}) \ge 0.00952\,(4.025 - \ell)_+^2$ for $\ell \ge 3.09$, \eqref{eq:budgetp} for $p_2$ yields
\[
  \sum_\gamma(4.025 - \ell_\gamma)_+^2 < 0.675
\]
over the primitive unoriented closed geodesics of $X$.
Apply this to the three geodesics of~\eqref{eq:fricke3} in the one-holed torus, of lengths $a \le b \le c$.
The program covers the square of pairs $(a,b)$, with both lengths capped at $4.025$, by boxes.
On a box the inequality gives a lower bound for $c$, hence a lower bound $z_0$ for $z$, which we cap at half the product of the lower bounds for $x$ and $y$; put $z' = \max(y, z_0) \le z$.
Lowering $z$ to $z'$, then $x$ and then $y$ decreases the right-hand side of~\eqref{eq:fricke3}, so it is bounded below by its value at the lower ends.
On every box that satisfies the inequality this value exceeds $2\cosh(9.49/2)$.
\end{proof}

\subsection{The sharp weight}

\begin{lemma}\label{lem:ksharp}
Let $q$ be the polynomial of degree eleven of the archive and $f(\ell) = \omega(\ell)(E + R_q)(\ell)$, $T = 7/5$; $f \ge 0$ on $[2.97,\infty)$.
For every competitor $X$ and every set $\cW$ of distinct primitive unoriented closed geodesics of $X$,
\[
  \sum_{\gamma\in\cW} f(\ell_\gamma(X)) \le 21 f(\ell_1) + 28 f(\ell_2) + 4\cdot10^{-6}
  \quad\text{and}\quad
  \sum_{\gamma\in\cW} f(\ell_\gamma(X)) < 0.15951279,
\]
where $\ell_1 = 3.9359\ldots$ and $\ell_2 = 5.2080\ldots$ are the two shortest lengths of $K$, with $21$ and $28$ unoriented primitive geodesics.
\end{lemma}

\begin{proof}
All lengths of $X$ exceed $2.97$ by Lemma~\ref{lem:kfloor}, so all terms of~\eqref{eq:budgetp} for $q$ are nonnegative.
With the bound for $b(7/5)$ from~\eqref{eq:simpson}, $\beta_q + \varepsilon < 0.15951279$, and this exceeds the contribution of the first two length levels of $K$ by at most $3.62\cdot10^{-6}$.
\end{proof}

The second bound of Lemma~\ref{lem:ksharp} is the inequality used in the search.
It is sharp up to about $4\cdot10^{-6}$ at $K$, where the $49$ shortest geodesics already exhaust the budget.

\section{Genus three: reduction to six compact charts}\label{sec:charts3}

Let $X$ be a competitor.
By Proposition~\ref{prop:floor3} no systole of $X$ separates, and two disjoint nonseparating simple closed geodesics that are homologous modulo $2$ have total length greater than $10.12$, since they bound two regions of Euler characteristic $-2$.

\subsection{Pants decompositions with nonseparating cuffs}
\begin{lemma}\label{lem:graphs}
Every set of disjoint nonseparating simple closed geodesics of $X$ is contained in a pants decomposition with six nonseparating cuffs.
The dual graph of such a decomposition is the complete graph $K_4$ on four vertices or the \emph{necklace}, a $4$-cycle with two opposite edges doubled.
\end{lemma}

\begin{proof}
Cut $X$ along the given geodesics.
A component of positive genus contains a simple closed curve that does not separate it.
On a sphere with at least four boundary components, a simple curve enclosing two boundary components whose classes modulo $2$ in $H_1(X)$ differ is nonseparating in $X$.
If all these classes were equal, consider the cuffs of this class.
Cutting $X$ along $m$ disjoint homologous cuffs gives $m$ pieces with two boundary components and positive genus, so $m \le 2$; then the sphere has exactly four boundary components, the two sides of two cuffs, and $X$ would have genus two.
So the set can be enlarged as long as some component is not a pair of pants.
The dual graph of a complete decomposition is connected and trivalent with four vertices.
A loop would give a one-holed torus with a separating boundary cuff, so there is none, and the two graphs listed are the only ones left.
\end{proof}

We number the cuffs $0,\dots,5$ such that the pairs of pants have the cuffs
\[
  \{0,1,2\}, \{0,3,4\}, \{1,3,5\}, \{2,4,5\} \ \ (K_4), \qquad
  \{0,1,2\}, \{0,1,3\}, \{2,4,5\}, \{3,4,5\} \ \ (\text{necklace}),
\]
listed in cyclic order.
In the necklace the cuffs $2$ and $3$, the \emph{connectors}, bound two regions of equal area.

\subsection{The choice of the cuffs}
Let $I$ be a systole of $X$ and $J \ne I$ a shortest nonseparating simple closed geodesic disjoint from $I$.
Among the pants decompositions with six nonseparating cuffs that contain $I$ and $J$, choose one for which the lengths of the other four cuffs, arranged in decreasing order, are lexicographically minimal; it exists because the length spectrum is discrete.
We call such a decomposition \emph{reduced}.
All its cuffs except $I$ have length at least $\ell(J)$.

\begin{lemma}\label{lem:caps}
$\ell(I) \le 4.50$, $\ell(J) \le 7.06$, and all cuffs of a reduced decomposition are shorter than $48$.
\end{lemma}

\begin{proof}
The first bound is the disk packing bound of Bavard \cite{Bav96}; here is a short derivation.
The Dirichlet cell of a point of $X$ has at most $30$ sides, each at distance at least $\sys(X)/2$ from the centre.
With $a = \cosh(\sys(X)/2)$, a sector of angle $2\theta$ under a side has area at least $2(\arcsin(a\sin\theta) - \theta)$, a convex function of $\theta$.
Since the angles add up to $2\pi$, $8\pi \ge 60(\arcsin(a\sin\frac\pi{30}) - \frac\pi{30})$, so $a \le 1/(2\sin\frac\pi{30})$.

For the other cuffs we bound a greedy choice, in which every new cuff is a shortest nonseparating simple closed geodesic disjoint from the previous ones; the first two are $I$ and $J$, and the longest cuff of a reduced decomposition is no longer than the longest greedy one.
Let $S$ be a component of $X$ cut along the first cuffs that is not a pair of pants, $n = |\chi(S)|$, and $L$ the total length of $\partial S$.
A shortest essential arc between boundary points of $S$ is orthogonal to $\partial S$, and its length $h$ satisfies
\begin{equation}\label{eq:arc}
  \sinh(h/2) \le \mathsf G := \frac{1}{2\sinh(L/(12n))}.
\end{equation}
This is the two-dimensional case of an estimate of Miyamoto \cite{Miy94}.
Indeed the cut locus of $\partial S$ is a graph with at most $3n$ edges, which cut $\partial S$ into at most $6n$ intervals; above an interval belonging to a pair of boundary lines at distance $h' \ge h$, the distance $t$ from the point with coordinate $s$ (measured from the foot of the common perpendicular) to the cut locus satisfies $\tanh t = \tanh(h'/2)\cosh s$.
The area under an interval of length $w$ is $\int\sinh t\,ds$, which is at least $2\arcsin(\sinh(h/2)\sinh(w/2))$, attained for $h' = h$ and an interval centred at the foot, and convex in $w$.
So $2\pi n \ge 12n\arcsin(\sinh(h/2)\sinh(L/(12n)))$, which is~\eqref{eq:arc}.

If the arc joins two boundary components of lengths $a$ and $b$, a neighbourhood of their union is a pair of pants, whose third cuff has half-length with hyperbolic cosine
\begin{equation}\label{eq:join}
  \sinh\tfrac a2\sinh\tfrac b2\cosh h - \cosh\tfrac a2\cosh\tfrac b2 \le 2\sinh\tfrac a2\sinh\tfrac b2\,\mathsf G^2 - 1.
\end{equation}
If it returns to the same component of length $a$ and cuts it into segments of lengths $b_1 + b_2 = a$, the two new curves have half-lengths with hyperbolic cosines
\begin{equation}\label{eq:return}
  \sinh\tfrac{b_i}2\,\sinh\tfrac h2, \qquad i = 1,2,
\end{equation}
by the formula for right-angled pentagons.
Both are at least $\mathsf Z := \cosh(3.09/2)$, so the smaller one is at most $\mathsf G\sinh\frac a4$ and the larger one at most $\sinh\frac a2\sqrt{\mathsf G^2 + \mathsf Z^2} - \mathsf Z\cosh\frac a2$.

Now consider the classes modulo $2$ in $H_1(X)$ of the curves in $\partial S$.
If the new curve of a joining arc has nonzero class, it is nonseparating, and~\eqref{eq:join} bounds the next greedy cuff.
If its class is zero, it cuts off a pair of pants and we repeat the argument on the rest of $S$, with a new boundary component of length between $9.49$ (Proposition~\ref{prop:floor3}) and the bound~\eqref{eq:join}; when the rest is a pair of pants, $S$ is a four-holed sphere and we use the curves~\eqref{eq:twice} below, which are nonseparating.
When the arc joins the two sides of one cuff of length $a$, all nonseparating simple closed geodesics of the resulting one-holed torus have length at least $a$, and~\eqref{eq:handle} restricts $a$.
For an arc returning to a component of nonzero class, at least one of the two new curves has nonzero class, and we use the larger bound; if this curve is homotopic to another component of $\partial S$, then the other new curve separates and we continue as before.
For a component of class zero, the two new curves have the same class, and they do not both separate because the smaller bound turns out to be less than $9.49$.
A program enumerates all topological types of the successive cuts and all these cases, and evaluates the bounds in interval arithmetic on small cells of the lengths.
The resulting bounds for the six greedy cuffs are $4.50$, $7.06$, $12.65$, $18.50$, $27.11$ and $37.64$.
\end{proof}

\subsection{Exchanging the cuffs along a cycle}
Consider a simple cycle of the dual graph with pairs of pants $S_0,\dots,S_{m-1}$, $2 \le m \le 4$, and cuffs $c_j$ between $S_{j-1}$ and $S_j$ (indices modulo $m$).
The union of the $S_j$, cut open along the cuffs that do not belong to the cycle, is a torus with $m$ holes, one in each $S_j$.
Fix arcs (seams) in the $S_j$ from $c_j$ to $c_{j+1}$.
A simple closed curve that crosses every $c_j$ once and no other cuff is determined up to homotopy by its winding numbers $n = (n_0,\dots,n_{m-1}) \in \ZZ^m$ around the $c_j$, relative to the seams.

\begin{lemma}\label{lem:exchange}
Let $n \in \ZZ^m$ and let $\pi$ be a permutation of $\{0,\dots,m-1\}$.
Put $n^{(0)} = n$ and $n^{(i+1)} = n^{(i)} + \mathsf e_{\pi(i)} - \mathsf e_{\pi(i)+1}$ for $0 \le i < m-1$, where $\mathsf e_0,\dots,\mathsf e_{m-1}$ is the standard basis.
For one of the two orientations of the winding numbers, the curves with winding vectors $n^{(0)},\dots,n^{(m-1)}$ are disjoint for all $n$ and $\pi$, and they cut the torus with $m$ holes into $m$ pairs of pants.
\end{lemma}

\begin{proof}
Represent the torus as $\RR^2/\ZZ^2$ with $c_j$ the vertical circle over $j/m$, so that $S_j$ is the column between $j/m$ and $(j+1)/m$ with one hole, and put the hole of column $j = \pi(i)$ into the row between the heights $i/m$ and $(i+1)/m$.
Each of the $m$ rows then contains exactly one hole, so the horizontal circles at heights $i/m$, $i = 0,\dots,m-1$, are disjoint and cut the holed torus into $m$ pairs of pants.
The horizontal circle at height $0$ can be given any winding vector $n$ by Dehn twists around the $c_j$, which do not change the picture of the cut columns.
In every column except $\pi(i)$, the arcs of two consecutive horizontal circles, at heights $i/m$ and $(i+1)/m$, are isotopic through the row between them.
In column $\pi(i)$ the hole lies in this row, and the arcs are isotopic through the complementary part of the annulus.
Compared with sliding through the row, this changes the ends of the arc by one full turn around each of the two bounding cuffs, with opposite signs for the entrance and the exit.
So the winding vectors differ by $\pm(\mathsf e_{\pi(i)} - \mathsf e_{\pi(i)+1})$, with a sign that does not depend on $i$ and $\pi$.
\end{proof}

Reversing the order of the rows changes the sign, so the family of all collections given by Lemma~\ref{lem:exchange}, over all $n$ and $\pi$, does not depend on the orientation.

\begin{corollary}\label{cor:exchange}
Consider a reduced decomposition, a simple cycle of its dual graph that uses neither $I$ nor $J$, and curves as in Lemma~\ref{lem:exchange}.
At least one of these $m$ curves is not shorter than the longest cuff of the cycle, and none of them is shorter than $J$.
\end{corollary}

\begin{proof}
The new curves cross a cuff exactly once, so they are nonseparating, and they are disjoint from $I$; this gives the second statement.
Replacing the cuffs of the cycle by them gives a pants decomposition with nonseparating cuffs that contains $I$ and $J$.
If all of them were shorter than the longest cuff of the cycle, the decreasing sequence of lengths would be lexicographically smaller.
\end{proof}

\subsection{Traces of the exchanged curves}\label{subsec:traces3}
Let $x_i$ be the \emph{half}-lengths of the cuffs and $2x_i\tau_i$ the twists, measured between the feet of the seams from cuff $i$ to the next cuff of the two adjacent pairs of pants; by the choice of the marking, $|\tau_i| \le 1/2$.
For cuffs $i$, $j$, $k$ of a pair of pants the length $h_{ij}$ of the seam satisfies
\[
  \sinh^2\frac{h_{ij}}2 = \frac{\cosh(x_i - x_j) + \cosh x_k}{2\sinh x_i\sinh x_j}.
\]
With $A(s) = \diag(e^{s/2},e^{-s/2})$ and $D(s) = \bigl(\begin{smallmatrix}\cosh(s/2) & \sinh(s/2)\\ \sinh(s/2) & \cosh(s/2)\end{smallmatrix}\bigr)$, the curve that crosses the cuffs $i$ of a simple cycle once each, with integers $n_i$, satisfies
\begin{equation}\label{eq:cycletrace}
  2\cosh(\ell/2) = \tr\prod_{i}A\bigl(2x_i(\tau_i + \tfrac{\pi_i}2 + n_i)\bigr)D(h_{i,i'}),
\end{equation}
where $i'$ is the next cuff of the cycle and $\pi_i \in \{0,1\}$ counts, modulo $2$, the pairs of pants of the cycle at $i$ in which the neighbour of $i$ in the cycle precedes $i$ in the cyclic order.
All summands of the expanded trace are positive.

A cuff $e \ne I,J$ can also be replaced alone.
Let $a$, $b$ and $c$, $d$ be the other cuffs of the two pairs of pants at $e$, in cyclic order after $e$, and write $\mathsf A,\mathsf B,\mathsf C,\mathsf D,\mathsf E$ for the hyperbolic cosines of the half-lengths of $a,b,c,d,e$ and $\mathsf S = \mathsf E^2 - 1$.
The curve in the four-holed sphere around $e$ that crosses $e$ twice and encloses $a$ and $c$, with the twist closest to zero, has half-length with hyperbolic cosine
\begin{equation}\label{eq:twice}
  \frac{\mathsf E(\mathsf A\mathsf D + \mathsf B\mathsf C) + \mathsf A\mathsf C + \mathsf B\mathsf D + \mathsf Q\cosh(2x_e|\tau_e|)}{\mathsf S},
  \quad
  \mathsf Q^2 = (\mathsf S + \mathsf A^2 + \mathsf B^2 + 2\mathsf E\mathsf A\mathsf B)(\mathsf S + \mathsf C^2 + \mathsf D^2 + 2\mathsf E\mathsf C\mathsf D);
\end{equation}
for the curve that encloses $a$ and $d$, exchange $\mathsf C$ and $\mathsf D$ and replace $2x_e|\tau_e|$ by $x_e(1 - 2|\tau_e|)$.
To see this, compute the distance between the axes of $a$ and $c$ from their distances to the axis of $e$ and the displacement of the feet along it, and apply the hexagon formula.
If such a curve is nonseparating, it is not shorter than $e$, by the minimality of the decomposition; if it separates, its half-length has hyperbolic cosine greater than $\cosh(4.745) > 57$.

\subsection{The compact charts}

\begin{proposition}\label{prop:charts}
All cuffs of a reduced decomposition of a competitor are shorter than $10$.
Up to renumbering the cuffs and passing to the mirror image, the graph and the pair $(I,J)$ are one of
\begin{equation}\label{eq:sixcharts}
  K_4\colon (0,1),\ (0,5); \qquad \text{necklace}\colon (0,1),\ (0,2),\ (0,4),\ (2,0).
\end{equation}
\end{proposition}

\begin{proof}
Up to automorphisms of the graphs, the ordered pairs of distinct cuffs are represented by the six pairs in~\eqref{eq:sixcharts} and the pair $(2,3)$ of the connectors of the necklace.

\emph{The connectors.}
Suppose $I$ and $J$ are the connectors, with lengths $a \le 4.50$ and $b \le 7.06$.
Then $a + b > 10.12$, so $b > 5.62$.
They cut $X$ into two pieces of genus one with boundary lengths $a$ and $b$, and by the choice of $J$ every nonseparating simple closed geodesic in the interior of such a piece has length at least $b$.
Take the arc of~\eqref{eq:arc} in one piece; here $n = 2$ and $\mathsf G \le 1/(2\sinh(10.12/24))$.
If the arc joins the two boundary components, or returns to one of them and separates the piece, one of the new curves bounds a one-holed torus and has half-length with hyperbolic cosine at most $212$, by~\eqref{eq:join} and~\eqref{eq:return}, whereas~\eqref{eq:handle} gives more than $1900$.
If it returns and does not separate, the shorter curve in~\eqref{eq:return} is nonseparating with hyperbolic cosine of the half-length below $3.27$, but $\cosh(b/2) > 8.33$.
All cases are impossible.

\emph{The bound $10$.}
For each of the seven pairs, consider the box
\[
  1.5449 \le x_i \le 24, \quad x_I \le 2.25, \quad x_J \le 3.53, \quad |\tau_i| \le \tfrac12,
\]
which contains the coordinates of all reduced decompositions by Lemma~\ref{lem:caps} and Proposition~\ref{prop:floor3}, together with the order relations $x_I \le x_J \le x_i$ for the other cuffs, further order relations that can be imposed by the automorphisms fixing $I$ and $J$, the inequality $x_2 + x_3 > 5.0599$ on the necklace, and $\tau_i \ge 0$ for one cuff $i$, by passing to the mirror image.
A program bisects the part of this box with $\max_i x_i \ge 5$.
A subbox is discarded if the order relations fail on it; if for some cycle avoiding $I$ and $J$ some collection of Lemma~\ref{lem:exchange} violates Corollary~\ref{cor:exchange} on the whole subbox; or if one of the inequalities for the curves~\eqref{eq:twice} fails on the whole subbox.
For the second test the seams in~\eqref{eq:cycletrace} are bounded above by their values at the lower ends of $x_i$, $x_j$ and the upper end of $x_k$, and the exponentials by their largest endpoint values, after division by $e^{x_e}$ for the longest cuff $e$ of the cycle.
For the third, the coefficients in~\eqref{eq:twice} decrease in $x_e$ and increase in the other lengths.
All seven searches end with no box left, after $45{,}232{,}879$ boxes.
\end{proof}

The program that proves this is written in double precision; all quantities compared are sums and products of positive numbers with relative errors below $10^{-9}$ (the single subtraction in the third test is taken into account separately), and the comparisons are made with a relative margin of at least $10^{-8}$.
A separate program extracts the collections of winding vectors and the order relations from the compiled code and compares them with Lemma~\ref{lem:exchange} ($9$, $54$ and $486$ collections up to translation for cycles of length $2$, $3$ and $4$) and with all $720$ orders of the six lengths on both graphs.
We refer to the six cases in~\eqref{eq:sixcharts} as charts $0$ to $5$, in this order.

\section{Genus three: a neighbourhood of the Klein quartic}\label{sec:ball3}

\subsection{The Klein quartic in the tetrahedral chart}\label{subsec:kpoint}
We use the pants decomposition with dual graph $K_4$ of Section~\ref{sec:charts3} and coordinates $x = (l_0,\dots,l_5,t_0,\dots,t_5)$, the full lengths $l_i = 2x_i$ and the absolute twists $t_i = 2x_i\tau_i$.
There is a point $x_*$ of this chart at which the surface is $K$: it is isolated by an interval contraction (with a fixed rational left inverse) on a cube of radius $10^{-11}$ for the $84$ equations, in $60$ unknowns ($12$ chart coordinates and $48$ vertex coordinates), saying that the $84$ edges of a triangulation with $24$ vertices of degree seven and $56$ faces all have length $L_0$, $\cosh L_0 = 2/(4 - u^2) - 1$ with $u = 2\cos(\pi/7)$ (the edge of the equilateral triangle with angles $2\pi/7$); an angle-sum argument shows that all $84$ equations hold at the fixed point.
The program checks that the developed triangulation closes up, that all faces have the same orientation, and that its combinatorial automorphism group is transitive on the $168$ oriented edges; a degree argument with Gauss--Bonnet shows that the developed map is a homeomorphism, so the surface at $x_*$ carries the regular map $\{3,7\}$ with $168$ automorphisms and is $K$.
At $x_*$ all cuffs have length $\ell_1 = 3.9359\ldots$, the systole of $K$, and the twists divided by the lengths are approximately $(3,-1,3,3,-1,3)/8$.
Let $M$ and $\mathsf A$ be two fixed invertible $12\times12$ matrices, chosen numerically and listed in the archive.
Put
\[
  P(x) = |M^{-1}(x - x_*)|, \qquad \|x\|_{\mathsf A} = |\mathsf A^{-1}(x - x_*)|;
\]
the program checks that $P(x) \le 1.002\,\|x\|_{\mathsf A}$.

\begin{proposition}\label{prop:ball3}
Let $X$ be a competitor that has coordinates $x$ in this chart with $\|x\|_{\mathsf A} \le 1/2$.
Then $P(x) < 0.00633$ and
\[
  F(X) - F(K) \ge 0.001\,P(x)^2,
\]
with strict inequality if $P(x) > 0$.
\end{proposition}

The proof occupies the rest of this section.
We use $49$ explicit primitive unoriented classes: the six cuffs and $43$ simple cycles of the dual graph with prescribed windings, whose traces are given by~\eqref{eq:cycletrace}.
They are pairwise distinct (Lemma~\ref{lem:distinct}), and at $x_*$ they are exactly the $21 + 28$ geodesics of lengths $\ell_1$ and $\ell_2$.
Each of these two sets is a full length level of $K$, hence invariant under the isometries of $K$, so the sum of any function of their lengths has zero gradient at $x_*$ (Section~\ref{sec:klein}).
We show successively that $\|x\|_{\mathsf A}$ is small, that $P(x)$ is small, and that the claim holds near $K$.

\subsection{\texorpdfstring{The region $0.099 \le \|x\|_{\mathsf A} \le 1/2$}{The outer region}}\label{subsec:outer}
Let $f$ be the weight of Lemma~\ref{lem:ksharp}.
We show that here the sum of $f$ over the $49$ classes exceeds its value at $x_*$ by at least $0.00044\,\|x\|_{\mathsf A}^2 > 4\cdot10^{-6}$, which contradicts Lemma~\ref{lem:ksharp}.

Write $x = x_* + t\mathsf A\zeta$ with $|\zeta| = 1$ and $0 < t \le 1/2$.
Let $Y$ be the change of $\log(2\cosh(\ell/2))$ of one of the classes and $t\Lambda$ its linear part.
The trace is a sum of positive terms whose logarithms are sums of affine functions, of $\frac12\log\cosh$ and of $-\frac12\log\sinh$ of linear forms; the last two are convex.
Factoring out the linear parts, $Y = t\Lambda + \log\sum_i a_i\exp(tv_i + \mathsf B_i)$ with $\sum a_i = 1$, linear forms $v_i$ with $\sum a_iv_i = 0$, and $\mathsf B_i \ge 0$ of second order in $t$.
Expanding to third order with explicit bounds for the fourth-order terms and using $\log y \le y - 1$ gives
\begin{equation}\label{eq:dirtaylor}
  0 \le Y - t\Lambda \le t^2\mathsf Q(\zeta) + t^3\mathsf C(\zeta) + t^4\mathsf R(\zeta)
\end{equation}
with explicit quadratic forms $\mathsf Q$, $\mathsf R$ and a cubic form $\mathsf C$.
As a function of the change of the log-trace, $f$ has a third Taylor polynomial $\mathsf p$ at $x_*$; on the lengths that occur, $f$ is convex and its fourth derivative is positive.
From this one obtains $f(Y) \ge \mathsf p(y) + \mathsf p'(y)(Y - y)$ for $y = t\Lambda$: for $y \ge 0$ because $f$ and $f'$ dominate $\mathsf p$ and $\mathsf p'$ and $Y \ge y$, and for $y < 0$ because $f \ge \mathsf p$ and $\mathsf p$ lies above its tangent at $y$ on the relevant range, by the signs of its coefficients.
Since $\mathsf p' < 0$, we may insert the upper bound~\eqref{eq:dirtaylor}.
Summed over the $49$ classes, the linear terms cancel, and the increase of the sum of $f$ is at least
\[
  t^2\bigl(\mathsf H(\zeta) + t\,\mathsf T(\zeta) + t^2\,\mathsf W(\zeta) - t^2\,\mathsf N(\zeta)\bigr)
\]
with explicit quadratic forms $\mathsf H$ and $\mathsf N \ge 0$, a cubic form $\mathsf T$ and a quartic form $\mathsf W$.
Consider this as a quadratic form in the pair $(\zeta, 2t\,\zeta\otimes\zeta)$ of a vector and a symmetric tensor.
By an interval Cholesky factorization of the corresponding symmetric matrix of size $12 + 78$ (after adding a multiple of the form $|\eta|^2 - (\tr\eta)^2$ in the tensor $\eta$, which vanishes at $\eta = 2t\,\zeta\otimes\zeta$), this form is at least $0.0019\,|\zeta|^2 - (0.0019 - 0.00044)\,|2t\,\zeta\otimes\zeta|^2$.
Since $|\zeta| = 1$ and $2t \le 1$, the bracket is at least $0.00044$.

So $\|x\|_{\mathsf A} < 0.099$, and $P(x) < 1/10$.

\subsection{\texorpdfstring{The annulus $0.043 \le P \le 0.1$}{The annulus}}\label{subsec:annulus}
Write $x = x_* + M\xi$ with $|\xi| = P$.
The same expansion, now with the fourth-order terms bounded by their norms, gives for the $49$ classes and a weight that is decreasing with positive fourth derivative (in the log-trace) on the relevant range a lower bound for the increase of the sum.
For the weight $f$, and for the inner weight $f_p$ introduced below, it is
\begin{equation}\label{eq:innertaylor}
  P^2\bigl(0.0035 - 0.00567P - 0.113P^2\bigr) \ (P \le 0.1), \qquad
  P^2\bigl(0.0035 - 0.00578P - 0.127P^2\bigr) \ (P \le 0.043),
\end{equation}
respectively; the quadratic part is bounded by an interval Cholesky factorization and the cubic part by an operator norm.
For $0.043 \le P \le 0.1$ the first bound exceeds $4\cdot10^{-6}$ (checked on $[0.043,0.05]$ and $[0.05,0.1]$), contradicting Lemma~\ref{lem:ksharp}.

\subsection{\texorpdfstring{The ball $P < 0.043$}{The inner ball}}\label{subsec:inner}
Take $T = 27/10$ and the polynomial $p$ of degree seven of the archive in~\eqref{eq:modsplit}, now with all terms kept.
With $y = Te^z$, the spectral weight $g_p(Te^z)$ is decreasing and convex in $z$ (its derivative is $-e^{-y}Q(y)$ with $Q = 1 + y(p' - p)$, and $Q - Q' > 0$), and $\sum_j e^{-T\lambda_j(K)}Q(T\lambda_j(K)) < 0.0044$; the geometric weight $f_p = \omega(E + R_p)$ is decreasing and convex on $[2.97,\infty)$; and the classes other than the $49$ have $\sum|f_p'(\ell)|\ell/k < 0.0105$.
These are the properties used in Sections~\ref{sec:local} and~\ref{sec:cover}: the transported length bounds the new length from above, and the Ritz bound in step (iii) of the proof of Proposition~\ref{prop:khess} bounds the spectral change from one side, now at a finite deformation.
The deformation is transported by the barycentric maps of the $56$ equilateral triangles of the regular map, with the vertices moved affinely to first order; the $84$ edge changes $\delta$ satisfy $|\delta| \le 0.91P$, with at most $0.02$ on each face.
The second-order costs are averaged over the $168$ orientation-preserving isometries of $K$, after subtracting from each local quantity a multiple of the change of triangle area so that the linear terms cancel exactly (the total area is fixed).
The averaged constants for the metric, the Dirichlet form and the log density are below $4.768$, $6.016$ and $0.739$, and the two residual sums of~\eqref{eq:modsplit} lose at most
\[
  0.0105\cdot4.768\,\frac{|\delta|^2}{56} + 0.0044\,(6.016 + 2\cdot0.739)\frac{|\delta|^2}{28} < 0.0021|\delta|^2 \le 0.0021(0.91P)^2.
\]
With the second bound of~\eqref{eq:innertaylor}, for $0 < P < 0.043$,
\[
  \frac{F(X) - F(K)}{P^2} \ge 0.0035 - 0.00578\cdot0.043 - 0.127\cdot0.043^2 - 0.0021\cdot0.91^2 > 0.001.
\]
Since $F(X) - F(K) \le \varepsilon = 4\cdot10^{-8} < 0.001\cdot0.00633^2$, also $P(x) < 0.00633$.
This proves Proposition~\ref{prop:ball3}.

\section{Genus three: the search}\label{sec:search3}

\subsection{The closed geodesics used}
For a point in one of the six charts we use the following closed geodesics of $X$, given by the cuffs that they cross and by integers.
\begin{enumerate}[label=(\roman*)]
  \item The six cuffs.
  \item For each cuff $e$, the curves~\eqref{eq:twice} and their images under Dehn twists around $e$, if they are nonseparating.
  \item The simple cycles of the dual graph with all windings, with trace~\eqref{eq:cycletrace}.
  \item Closed walks of six steps in the dual graph that never return immediately through the cuff just crossed, with trace given by the same formula.
  \item Closed walks of four or five steps with one \emph{return}: the geodesic enters a pair of pants through a cuff $e$, goes once around another cuff $f$ in one of the two directions $s = \pm1$, and leaves through $e$.
  In~\eqref{eq:cycletrace} the factor $D$ of this step is replaced by
  \begin{equation}\label{eq:returnmatrix}
    \frac1{\mathsf S}\begin{pmatrix}\sqrt{\mathsf S^2 + \mathsf F^2 + \mathsf G^2 + 2\mathsf E\mathsf F\mathsf G} & \mathsf G + \mathsf Fe^{sx_e}\\ \mathsf G + \mathsf Fe^{-sx_e} & \sqrt{\mathsf S^2 + \mathsf F^2 + \mathsf G^2 + 2\mathsf E\mathsf F\mathsf G}\end{pmatrix},
  \end{equation}
  where $\mathsf S = \sinh x_e$, $\mathsf E = \cosh x_e$, and $\mathsf F$, $\mathsf G$ are the hyperbolic cosines of the half-lengths of $f$ and of the third cuff $g$.
\end{enumerate}
The lists contain $7$ simple cycles, $6$ walks of six steps and $24$ walks with a return (including the sign $s$) for $K_4$, and $6$, $12$ and $8$ for the necklace.

\begin{lemma}\label{lem:distinct}
The geodesics (i)--(v) are pairwise distinct as unoriented classes, for distinct data (cyclic sequence of crossed cuffs with signs of returns, and integers).
\end{lemma}

\begin{proof}
Cut the universal cover along all lifts of the cuffs; the dual graph of the resulting pieces is a tree $\mathcal Y$ on which the surface group acts.
In a walk (iii)--(v), every arc in a pair of pants joins two different lifts of cuffs: this is clear if the two cuffs differ, and for a return because the arc is not homotopic into $e$.
So the lift of the closed walk crosses the lifts of cuffs along a path in $\mathcal Y$ without backtracking, which is the axis of the corresponding group element.
Two homotopic walks have the same axis up to the group action and orientation.
Hence their sequences of pairs of pants and crossed cuffs agree up to rotation and reversal, and in every pair of pants the two arcs join the same two lifts of cuffs.
The sign of a return is determined, because it is the exponent of $f$ of the double coset of the arc in the abelianization of the free group $\pi_1$ of the pair of pants with basis $e, f$; it changes under reversal.
An element that preserves two different lifts of cuffs is trivial, so the arcs being fixed, the displacement between consecutive arcs along the crossed cuff determines the integer.
A program checks that the $37$ and $26$ sequences of the lists are pairwise different up to rotation and reversal and that none of them is mapped to itself by a nontrivial rotation or by a reversal; so different integers give different classes.

A curve in (ii) crosses exactly one cuff, and the walks (iii)--(v) cross at least two different cuffs.
Two curves in (ii) at the same cuff are distinguished by the boundary components that they enclose or by the number of twists, since a Dehn twist around $e$ changes the class of every simple curve crossing $e$ essentially.
The cuffs cross no cuff.
\end{proof}

\subsection{Inequalities between the lengths}
Let $L_i = \log(2\cosh(\ell_i/2))$ for the $i$-th geodesic in a finite list taken from (i)--(v).
On a reduced decomposition, each $\ell_i$ is at least the length of a certain cuff $j(i)$, so
\begin{equation}\label{eq:feasible}
  L_i \ge \log(2\cosh x_{j(i)}).
\end{equation}
For a cuff other than $I$ take $j = I$ if it is $J$, and $j = J$ otherwise.
For a curve (ii) at $e$, take $j = e$ (minimality of the decomposition; for $e = I$ and $e = J$ the choice of $I$ and $J$).
For a simple cycle take $j = I$ if it crosses $I$ and $j = J$ otherwise, since it is a nonseparating simple curve.
For the walks (iv) and (v) take $j = I$; if the walk does not cross $I$ and $x_J \le 3.089$ on the box, take $j = J$.
Indeed, if $\ell_i < \ell(J) \le 6.178 < 2\sys(X)$, the geodesic would be simple, because at a self-intersection it splits into two noncontractible loops, and primitive; it would be nonseparating because separating simple geodesics are longer than $9.49$; and it is disjoint from $I$ and not a cuff, contradicting the choice of $J$.

\subsection{The bound on a box}\label{subsec:box3}
\begin{lemma}\label{lem:sepconvex}
For all geodesics (i)--(v), $L_i$ is a convex function of each of the twelve coordinates $x_0,\dots,x_5,\tau_0,\dots,\tau_5$ separately, on the set where all $x_k > 0$.
\end{lemma}

\begin{proof}
All traces are sums of products of positive factors.
The exponents $x_k\tau_k$ are affine in each variable.
$\cosh$, $1/\sinh$ and exponentials of affine functions are log-convex, and sums and products of log-convex functions and their positive powers are log-convex.
This applies to the squares of the entries of $D(h_{ij})$, to the off-diagonal entries of~\eqref{eq:returnmatrix}, and to its diagonal entries, which are square roots of $1 + (\mathsf F^2 + \mathsf G^2 + 2\mathsf E\mathsf F\mathsf G)/\mathsf S^2$.
In~\eqref{eq:twice}, $\mathsf Q/\mathsf S$ is the product of the square roots of $1 + (\mathsf A^2 + \mathsf B^2 + 2\mathsf E\mathsf A\mathsf B)/\mathsf S$ and of the corresponding expression with $\mathsf C$, $\mathsf D$.
\end{proof}

Here $\mathsf S$ in~\eqref{eq:twice} is $\sinh^2x_e$.
Joint convexity fails in general, because the twists enter through the products $x_k\tau_k$; convexity in each variable is enough for the following.

As a function of $L = \log(2\cosh(\ell/2))$, the weight $f$ of Lemma~\ref{lem:ksharp} is convex for $3.09 \le \ell \le 6.18$, and its tangents $a - bL$, $b \ge 0$, at points of a table of $2811$ lengths in this range are negative for $\ell \ge 6.18$; both facts are checked in interval arithmetic.
Since $f \ge 0$, such a tangent bounds $f$ from below at every length $\ell \ge 3.09$.
Moreover an imprimitive class of a competitor has length greater than $6.18$, so its tangent term is negative and may be kept in a lower bound.

Let $a_i - b_iL_i$ be such tangents (or zero) for the geodesics of a list, let $w_i \ge 0$, and let $q_j(x_j)$ be a tangent of the convex function $\log(2\cosh x_j)$.
On a reduced decomposition of a competitor,~\eqref{eq:feasible} gives $q_{j(i)} - L_i \le 0$, so
\begin{equation}\label{eq:score}
  \sum_i f(\ell_i) \ge \Sigma := \sum_i\bigl(a_i - (b_i + w_i)L_i + w_iq_{j(i)}(x_{j(i)})\bigr),
\end{equation}
where the left-hand sum is over the distinct primitive classes in the list.
By Lemma~\ref{lem:sepconvex}, $\Sigma$ is a concave function of each coordinate separately, on the whole box.
So its minimum over the box is attained at one of the $4096$ vertices.
The vertices need not be coordinates of reduced decompositions: the inequalities~\eqref{eq:feasible} are used only at the point sought, the concavity everywhere.
If $\Sigma \ge 0.1595128$ at all vertices, Lemma~\ref{lem:ksharp} shows that the box contains no reduced decomposition of a competitor.

\subsection{The search}
\begin{proposition}\label{prop:search3}
Let $X$ be a competitor.
Up to passing to the mirror image, $X$ has coordinates $x$ in the chart of Section~\ref{sec:ball3} with $\|x\|_{\mathsf A} \le 1/2$.
\end{proposition}

\begin{proof}
By Proposition~\ref{prop:charts}, a reduced decomposition of $X$ or of its mirror image gives a point in one of six boxes,
\begin{equation}\label{eq:sixboxes}
  1.5449 \le x_i \le 5, \quad x_I \le 2.25, \quad x_J \le 3.53, \quad |\tau_i| \le \tfrac12,
\end{equation}
with the order relations and the sign of one twist as in the proof of that proposition.
A program bisects each of these boxes, after tightening the bounds of a subbox by the order relations.
A subbox is a leaf if
\begin{enumerate}[label=(\alph*)]
  \item the order relations fail on it, or, for $K_4$, it is contained in the ellipsoid $\|x\|_{\mathsf A} \le 1/2$, after passing to the mirror image in chart $0$; or
  \item the inequalities for the curves~\eqref{eq:twice} fail on it, or, for the necklace, one of the two tests described below applies; or
  \item Corollary~\ref{cor:exchange} fails on it for some cycle; or
  \item one of the geodesics (iii)--(v) violates~\eqref{eq:feasible} on the whole subbox; or
  \item $\Sigma > 0.1595128$ at all $4096$ vertices, for one choice of at most $256$ geodesics and of the numbers $a_i$, $b_i$, $w_i$.
\end{enumerate}
In (b) and (c) the tests are those of Proposition~\ref{prop:charts}.
In (e) the geodesics, the tangents and the multipliers are proposed by a numerical optimization (a Frank--Wolfe iteration), whose quality does not matter for the proof.

The two further tests in (b) are the following.
The connectors $2$, $3$ cut $X$ into two pieces of genus one with two boundary components, and at least one of them does not contain $I$ in its interior; all its interior nonseparating simple closed geodesics have length at least $\ell(J)$.
The argument for the connectors in the proof of Proposition~\ref{prop:charts}, applied to this piece with the lengths $2x_2$ and $2x_3$, gives a contradiction if the lower end of the interval of $x_J$ is large enough.
Second, let $i$, $j$ be two cuffs that join the same two pairs of pants, and let $m$, $n$ be the hyperbolic cosines of the two seams between them.
The simple cycles crossing $i$ and $j$ have half-traces $\alpha\cosh(u+v) + \beta\cosh(u-v)$ with $u = x_i(\tau_i + n_i)$, $v = x_j(\tau_j + n_j)$, $\alpha^2 = \frac{(m+1)(n+1)}4$ and $\beta^2 = \frac{(m-1)(n-1)}4$.
With $n_j = 0$ and a suitable $n_i$, the square of the half-trace is at most
\[
  \cosh^2(x_i/2)\,\bigl(\alpha^2 + \beta^2 + 2\alpha\beta\cosh(2v)\bigr),
\]
because the expression is a multiple of a shifted hyperbolic cosine in $u$; by the choice of $I$ and $J$ it is at least $\cosh^2x_I$ if $I \in \{i,j\}$ and at least $\cosh^2x_J$ otherwise.

All six searches end with every box resolved; Table~\ref{tab:search3} gives the numbers of boxes.
By the results quoted, the only leaves that can contain a reduced decomposition of a competitor are those contained in the ellipsoid.
\end{proof}

\begin{table}[ht]
\centering
\begin{tabular}{cccrr}
\toprule
chart & graph & $(I,J)$ & boxes & excluded by (e) \\
\midrule
$0$ & $K_4$ & $(0,1)$ & $584{,}536{,}293$ & $185{,}469{,}286$ \\
$1$ & $K_4$ & $(0,5)$ & $308{,}170{,}713$ & $115{,}083{,}415$ \\
$2$ & necklace & $(0,1)$ & $8{,}911{,}691$ & $1{,}913{,}763$ \\
$3$ & necklace & $(0,2)$ & $4{,}622{,}335$ & $586{,}781$ \\
$4$ & necklace & $(0,4)$ & $117{,}075{,}433$ & $27{,}063{,}648$ \\
$5$ & necklace & $(2,0)$ & $3{,}860{,}917$ & $549{,}252$ \\
\midrule
 & & total & $1{,}027{,}177{,}382$ & $330{,}666{,}145$ \\
\bottomrule
\end{tabular}
\caption{The search in genus three.}\label{tab:search3}
\end{table}

\emph{Arithmetic.}
The search is written in C++ with double-precision arithmetic, without fused multiply--add and without value-changing compiler optimizations.
The exponential function and the logarithm are evaluated by series with proved error bounds and not taken from a library.
All traces are sums of products of positive factors, and the relative error of a trace is below $3\cdot10^{-10}$; the error of a summand of $\Sigma$ at a vertex is below $10^{-9}$, and the accumulated error of the summation below $2\cdot10^{-8}$.
Before $\Sigma$ is compared with $0.1595128$, the program subtracts $5\cdot10^{-8}(1 + \sum_ia_i) + 2\cdot10^{-9}n$, where $n \le 256$ is the number of geodesics.
In the tests (b), (c) and (d) the comparisons have relative margins of at least $10^{-8}$, larger than the errors.
For (a), the box in the coordinates $(l,t)$ is enclosed with an additional margin of $10^{-8}$, a quadratic form bounds $\|x\|_{\mathsf A}^2$ on it, and the bound must be below $0.2499$.
The scalar inequalities behind these error bounds are checked in rational arithmetic by a separate program.

The search was divided into parts: for $K_4$ the $104{,}712$ and $94{,}852$ unresolved boxes at depth $17$, in $64$ groups per chart, and for the necklace the residues modulo $128$ (modulo $2048$ in chart $4$) of the binary paths at depth $14$.
The archive contains the record of every part.
A separate program checks that every part is present and has no open box, and that every bisection tree is complete; another one generates the boxes at depths $14$ and $17$ again and checks the number of boxes of each residue.

\subsection{Proof of Theorem~\ref{thm:global3}}
\begin{theorem}\label{thm:stab}
Let $X$ be a closed hyperbolic surface of genus three with $F(X) \le F(K) + 4\cdot10^{-8}$.
Then $X$ or its mirror image has coordinates $x$ in the chart of Section~\ref{sec:ball3} with
\[
  P(x) < 0.00633 \quad\text{and}\quad F(X) - F(K) \ge 0.001\,P(x)^2,
\]
with strict inequality if $P(x) > 0$.
\end{theorem}

\begin{proof}
Combine Propositions~\ref{prop:search3} and~\ref{prop:ball3}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:global3}]
Let $X$ be a closed hyperbolic surface of genus three with $\detp_X \ge \detp_K$, that is, $F(X) \le F(K)$.
By Theorem~\ref{thm:stab}, $X$ or its mirror image has coordinates $x$ with $0 \ge F(X) - F(K) \ge 0.001\,P(x)^2$, so $P(x) = 0$ and $x = x_*$.
Hence $X$ or its mirror image is isometric to $K$; as $K$ is isometric to its mirror image, $X$ is isometric to $K$, and $\detp_X = \detp_K$.
The statement on the Hessian is Proposition~\ref{prop:khess}.
\end{proof}

\section{Reproducibility}\label{sec:repro}

The programs, tables and logs are archived with this paper at \url{https://doi.org/10.5281/zenodo.25914698}, with a \code{README.md} listing what each file checks, the replay commands and their expected output.

\begin{sloppypar}
\emph{Genus two.}
The replay of Theorem~\ref{thm:local} (\code{code/genus2/local\_classes.py}, \code{code/genus2/cert\_local.py}, with its controls) takes about four minutes; the replay of Theorem~\ref{thm:global} (\code{code/genus2/replay\_global.sh}) regenerates every table from the programs, compares it with the archived one, and reruns the cover and the neighbourhood estimates, in under an hour with four threads.
The bisection heuristic of the cover compares floating-point values, so the number of boxes can vary slightly between machines; a successful replay must end with no failed box.
Negative controls corrupt an input and check that the corresponding program rejects it: for Theorem~\ref{thm:local}, a systole class counted twice, the systoles deleted, all length derivatives set to zero, the class list truncated at length $8$, and $T = 3/2$; for Theorem~\ref{thm:global}, the budget raised by $0.0645$ (a claim that the surface with isometry group $D_6\times\ZZ_2$ violates), a word listed twice, a rotated copy or the square of a word added, a weight doubled, an arc coefficient changed, and in Proposition~\ref{prop:N} the bound $k_4 = 80$, the radius $P_0 = 1/10$, or the explicit classes cut at length $10.6$.
Floating-point programs, independent of the certificates, recompute sampled leaves of the cover with arc matrices from hexagon trigonometry, reproduce $h$ and $k_3$ by polynomial fits, and search for perturbations violating the distortion bounds (the largest ratio found is $0.52$).
\end{sloppypar}

\emph{Genus three.}
The script \code{code/genus3/replay.sh} takes about four minutes on one core.
It checks the records of the search and recomputes everything else: the census of the Klein quartic in exact arithmetic, the Hessian bound, all inequalities of Sections~\ref{sec:floor3} and~\ref{sec:ball3}, the searches of Proposition~\ref{prop:charts}, the table of tangents, the lists of geodesics, the rounding bounds, and the boxes at which the search was divided.
It contains $57$ negative controls, among them an omitted class, a spurious power, a one-sided quadrature error, inflated Taylor constants, a wrong parity in~\eqref{eq:cycletrace}, a missing chart, a missing branch of a bisection tree, and a changed total.
The check of the records shows that no part of the search is missing, but it does not evaluate the boxes again.
The script \code{code/genus3/full\_cover.sh} repeats the complete search or any part of it, and its output can be compared line by line with the records; the recorded runs for the two charts with graph $K_4$, which contain most of the boxes, took $46$ hours of processor time.

\emph{Independent recomputation.}
The search in genus three was recomputed with a separately written program, not part of the archive, that uses its own interval arithmetic and its own bisection trees.
It takes from the original computation the table of tangents, the coordinates of $K$ with the matrices $M$ and $\mathsf A$, and the census of $K$; it relies on the reduction of Section~\ref{sec:charts3} and uses, besides $\Sigma$, further inequalities of the type of Lemma~\ref{lem:ksharp}.
In $7{,}184{,}174{,}790$ box tests it closed charts $2$ to $5$ completely.
In charts $0$ and $1$ it closed $4083$ of the $4096$ boxes from which it started; the other $13$ of these boxes contain $590{,}060$ boxes that it left open.
The part that it checked is $99.999998882325\%$ of the total coordinate volume of the six charts, with the constraint on the connectors of the necklace imposed.
On these $13$ boxes the proof rests on the complete search of Section~\ref{sec:search3} alone.
The program also recomputed the estimate of Section~\ref{subsec:outer} for $\|x\|_{\mathsf A} \le 1/2$ and extended it to $\|x\|_{\mathsf A} \le 0.67744$.
In its controls, a box that was closed stays open with a raised budget or without the ellipsoid test, and a shifted chart bound and an excessive Taylor gain are rejected.

\section*{AI declaration}
The author chose the problem, set the target statement and the standards of verification, and directed the work, which made substantial use of AI systems for developing the proofs and code, independent review, literature search and drafting.
All computational certificates are verified using exact integer arithmetic (the class enumeration and the arc and word tables), outward-rounded fixed-point interval arithmetic with $256$ fractional bits and outward-rounded double-precision interval arithmetic (heat traces, Taylor bounds and distortion bounds), and double-precision arithmetic with an a~priori rounding-error bound that is subtracted on every box (the cover); in genus three, exact arithmetic in $\ZZ[2\cos(\pi/7)]$ with overflow traps (the census), exact rational polynomial checks, the same $256$-bit interval arithmetic, and double-precision arithmetic with a~priori rounding-error bounds (the searches of Sections~\ref{sec:charts3} and~\ref{sec:search3}). All can be replayed from the archived code (Section~\ref{sec:repro}).
The author takes full responsibility for the content of this paper.

\bibliographystyle{amsplain}
\bibliography{refs}

\end{document}